\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=160mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array,tabularx,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{hyperref}
\definecolor{sea}{HTML}{13536F}
\definecolor{rust}{HTML}{963D16}
\definecolor{pale}{HTML}{E8F1F3}
\hypersetup{colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,
pdftitle={Impure affine Springer fibres, odd link homology and freeness of generalized Haiman ideals},pdfauthor={Eren Ercan}}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\LL}{\mathcal L}
\newcommand{\NN}{\mathcal N}
\newcommand{\FF}{\mathfrak F}
\newcommand{\m}{\mathfrak m}
\newcommand{\p}{\mathfrak p}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Ext}{\mathcal E\!xt}
\newcommand{\Hom}{\mathcal H\!om}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\pd}{\operatorname{pd}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\FT}{\mathrm{FT}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\HHH}{\mathrm{HHH}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\linkto}[2]{\hyperref[#1]{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{thm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\numberwithin{equation}{section}
\microtypesetup{expansion=false}
\title[Impure affine Springer fibres]{Impure affine Springer fibres, odd link homology\\ and freeness of generalized Haiman ideals}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{28 December 2026}
\usetikzlibrary{fit,decorations.pathreplacing}
\usepackage{mathrsfs,graphicx,xurl}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\one}{\mathbf 1}
\newcommand{\HH}{\mathcal H}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\lct}{\operatorname{lct}}
\newcommand{\fpt}{\operatorname{fpt}}
\newcommand{\F}{\mathbb F}
\newcommand{\dd}{\mathfrak d}
\newcommand{\Fl}{\mathfrak F}
\newcommand{\DB}{\underline{\Omega}^{0}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Fla}{\operatorname{Fl}}
\newcommand{\HY}{\operatorname{HY}}
\newcommand{\super}{\mathscr R}
\hypersetup{pdftitle={Impure affine Springer fibres, odd link homology and freeness of generalized Haiman ideals},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
We disprove the purity conjecture of Goresky, Kottwitz and MacPherson. The split diagonal with eigenvalues $c_i z^{w_i}$ for distinct nonzero $c_i$ and $w=(6,6,4,4,2,2)$ has odd affine Springer homology. So does every such list with at least nine distinct positive integral valuations. The corresponding links have odd homology in Hochschild degree zero, contradicting Kivinen and Trinh's KhR-vs-Quot conjecture. Both punctual Hilbert and normalization Quot schemes fail purity at every sufficiently large length. We compute the first Tor character on six points and classify freeness of generalized Haiman ideals through seven. At eight we characterize all lists of projective dimension two and decide freeness whenever the last weight is at most one. Two valuation levels suffice in every rank from sixteen on. The six-branch obstruction extends to connected reductive groups with a Levi subgroup of semisimple type $A_5$, including $E_6,E_7,E_8$. For any link containing a sublink of unknots with either obstructed pattern on six or seven components, both homological parities occur. We give a subtorus test for recovering the weight filtration and prove Turner's ideal Hilbert series formula through eight points. The proof determines the canonical and log canonical ranges in Scala's conjecture on isospectral Hilbert schemes.
\end{abstract}
\maketitle\enlargethispage{4pt}
{\small\setlength{\baselineskip}{10.6pt}\tableofcontents}
\smallskip
\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.30\linewidth} >{\raggedright\arraybackslash}X r@{}}
\toprule
Hypotheses & Conclusion & Proof\\\midrule
Six entries satisfying \eqref{eq:test} & Impurity and odd homology on the affine Grassmannian. Failure of KhR-vs-Quot in Hochschild degree zero. & \linkto{pr:A}{A}, \linkto{pr:KT}{\ref*{c:KT}}\\
Any decreasing six-entry list & Freeness criterion and two explicit terms for the first Tor character. & \linkto{pr:B}{B}, \linkto{pr:C}{C}\\
Split regular integral diagonal & Purity, evenness and equivariant freeness are equivalent. The nonfree locus is determined by sublists. & \linkto{pr:D}{D}\\
Impure split fibre & Failure at every sufficiently large length for the two projective truncations. & \linkto{pr:E}{E}\\
Split regular integral diagonal & Test by subtori for the comparison map. Weight formula for torsion-free equivariant homology. Finite diagram in all cases. & \linkto{pr:R}{F}, \linkto{pr:W}{G}, \linkto{pr:F}{H}, \linkto{pr:boxes}{I}\\
Ordered plane points & Scala's thresholds and Turner's ideal series through eight points. & \ref{is:iso}, \ref{fl:hilb}\\
Up to seven points & Two forbidden sublists for freeness. First failure with all six-point restrictions free. & \ref{ha:ab}, \ref{ha:topo}\\
Eight points & Second Tor, freeness for $w_8\le1$ and new minimal obstructions. & \ref{ha:eight}, \ref{ha:extra}\\
Links with unknotted components & Torsion, linking numbers and the splitting image. & \ref{un:main}\\
Products of alternants & A cycle surviving in the intersection in bidegree $(27,50)$. & \ref{cy:algebra}\\
Two valuation levels & Impurity from rank sixteen and unbounded Tor degrees for the pair ideals. & \ref{bi:top}, \ref{bi:tor}\\
\bottomrule
\end{tabularx}
\end{center}
\medskip
\noindent
A split affine Springer fibre carries a torus action with a discrete fixed locus. Each root sees only two branches. Under purity the pairs determine the homology. On six points the pair ideals can force impurity. We first compute that obstruction, then ask when the same ideals still recover the homology. A finite diagram gives a way to test the comparison.
\clearpage
\section{An example with three root valuations}\label{sec:ex}
Let $\gamma=\diag(c_i z^{w_i})$ with $w_1\ge\cdots\ge w_n>0$ integers and $c_i\in\C^*$ pairwise distinct. The affine Springer fibre $X_\gamma$ consists of the $\C[[z]]$-lattices in $\C((z))^n$ preserved by $\gamma$. We take complex homology by direct limit over projective stages. For weights we use the dual of the cohomological convention, so purity in degree $i$ means weight $-i$. Write $\FT_j$ for the positive full twist on the first $j$ strands, and $w_{n+1}=0$.
\begin{thm}\label{th:A}
Suppose six entries in their given order, denoted by $v_1,\ldots,v_6$, satisfy
\begin{equation}\label{eq:test}
\boxed{\qquad v_2-v_3\ge2,\qquad v_4-v_5\ge2,\qquad v_6\ge2.\qquad}
\end{equation}
Then $X_\gamma$ is impure, has nonzero odd homology and fails equivariant formality for the diagonal torus. The closure of
$\prod_{j=2}^n\FT_j^{w_j-w_{j+1}}$
has odd triply graded homology in Hochschild degree zero, in Turner's grading.
\end{thm}
\noindent The componentwise smallest list satisfying \eqref{eq:test} is $(6,6,4,4,2,2)$. Its braid is $\FT_2^2\FT_4^2\FT_6^2$.
Among any nine distinct positive values take positions $1,2,4,5,7,8$ in decreasing order. The list $(8,7,6,5,4,3,2,1)$ shows sharpness for this selection rule.
Theorem~\ref{th:A} contradicts Goresky, Kottwitz and MacPherson's Conjecture 5.3 \cite{GKM} and Turner's Conjecture 3.8 \cite{T} and parity predictions \cite[Conjectures 1.2 and 1.4]{T4}. The equal-valuation theorem \cite{eq} applies in every size. The examples here have unequal orders of root differences.

\subsection*{The pair ideals}
Set $R=\C[x_1,y_1,\ldots,x_n,y_n]$, $S=\C[y_1,\ldots,y_n]$, $P_{ij}=(x_i-x_j,y_i-y_j)$ and
\[
 I_w=\bigcap_{i<j}P_{ij}^{w_j},\qquad
 I_w^\times=I_w[(x_1\cdots x_n)^{-1}],\qquad
 \alpha_j=w_j-w_{j+1}.
\]
Allow zero entries for the ideals. The weights of $x,y$ on functions are $q,t$.
\begin{thm}\label{th:B}
For $n\le5$ the two ideals are free over $S$. For $n=6$ both have projective dimension one precisely when
$\alpha_2,\alpha_4,\alpha_6\ge2$. In every other six-point case they are free.
\end{thm}

At one common point the flags of six plane quotients can vary in six dimensions, one more than expected. Figure~\ref{fig:Z} explains the role of the even indices.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=.91cm,>=Stealth,font=\small]
\node[sea] at (0,0.62) {\textbf{One quadratic relation at length five}};
\node[draw=sea,fill=pale,rounded corners=2pt,minimum width=4.95cm,minimum height=.88cm] (q) at (0,-.15) {$T\subset\Sym^2 V,\quad \dim T=1$};
\foreach \x/\j/\f/\g in {-4.95/2/{V}/{\PP^1},0/4/{{\Sym^2 V}\mathbin{/}T}/{\PP^1},4.95/6/{T\oplus ({\Sym^3 V}\mathbin{/}VT)}/{\PP^2}}{
\node[draw=sea,rounded corners=1.5pt,text width=4.35cm,minimum height=1.45cm,align=center] (b\j) at (\x,-2.03) {Length $\j$ \quad $\g$\\[4pt] $\f\twoheadrightarrow H_{\j}$};
\draw[->,sea] (b\j.south) -- +(0,-.52);
\node[rust] at (\x,-3.62) {$\deg_{H_\j}=\alpha_{\j}-2$};
}
\draw[->,sea] (q.south) -- (b4.north);
\draw[->,sea] (q.east) -| (b6.north);
\node[align=center] at (-4.95,-.24) {Independent\\ tangent direction};
\draw[->,sea] (-4.95,-.72) -- (b2.north);
\end{tikzpicture}
\caption{With $V=\langle X,Y\rangle$, fix the relation $T$ and vary the three quotient lines. The canonical bundle contributes $-2,-2,-3$ on the fibres. The inverse canonical bundle of the ambient flag scheme adds one at length six. The resulting degrees are exactly the three tests for a section.}
\label{fig:Z}
\end{figure}

We prove the criterion and compute all of $\Tor_1^S(I_w,\C)$, including the contribution from the nonreduced structure.
The calculation gives for the smallest example
\begin{equation}\label{eq:small}
 \ch\Tor_1^S(I_w,\C)=
 \frac{q^{11}t^{20}+q^{12}t^{19}+2q^{13}t^{18}+q^{14}t^{17}+q^{15}t^{16}}{1-q}.
\end{equation}
For $w=(20,20,14,11,5,3)$ it gives dimension four in bidegree $(27,50)$. The cycle in Theorem~\ref{cy:algebra} exhibits one class there and also lifts it from a product of alternant ideals.
The two-level examples in Theorem~\ref{bi:top} remain independent of this criterion.
\section{The punctual flags of largest dimension}\label{sec:geometry}
Write $\FF_n$ for the full flag Hilbert scheme of the affine plane. Its points are chains
\[
 \C[X,Y]\longrightarrow B_n\longrightarrow B_{n-1}\longrightarrow\cdots\longrightarrow B_1
\]
of quotient algebras of the indicated lengths. The action of $X,Y$ on $\ker(B_j\to B_{j-1})$ gives $(x_j,y_j)$, where $B_0=0$. The resulting map to $\operatorname{Spec} R$ is projective by Hilbert--Chow. Write $L_j=\det B_j$ for the tautological determinant.

For the relation between punctual flags and commuting varieties see \cite{BE}. Use $\PP(E)$ for one-dimensional quotients of $E$. Fix the origin with maximal ideal $\m$ and put
\[
 V=\langle X,Y\rangle,\quad U=\Sym^2 V,\quad
 T\subset U\otimes\OO_{\PP(U^*)},\quad Q=U/T,\quad
 W=\Sym^3 V/(VT),\quad E=T\oplus W ,
\]
where $T$ is the tautological subline on the plane of lines in $U$.
Define
\begin{equation}\label{eq:Z}
 Z=\PP(V)\times\big(\PP(Q)\times_{\PP(U^*)}\PP(E)\big)
\end{equation}
with quotient lines denoted by $A,B,C$ respectively ($H_2,H_4,H_6$ in Figure~\ref{fig:Z}). The subschemes of lengths three and five have ideals $\m^2$ and $I_5=T+\m^3$. Choose the quotient of $V$ for length two, the quotient of $Q$ for length four, and the quotient of $I_5/\m I_5=E$ for length six. These choices recover the flag functor with the two indicated ideals fixed as specified. They define a closed smooth subvariety of the punctual flag scheme. Indeed the conditions at three and five are closed and the projective bundles represent the remaining choices in families.

\begin{lemma}\label{l:dim}
The maximal dimensions of the punctual full flag schemes for $1\le n\le6$ are $0,1,2,3,4,6$. At six there is just one component of dimension six, with reduction $Z$.
\end{lemma}
\begin{proof}
A curvilinear quotient has a unique flag and varies in dimension $n-1$, by writing the scheme as a graph over one coordinate. At length three the only other algebra is $\C[X,Y]/\m^2$. At length four a noncurvilinear quotient has Hilbert function $(1,2,1)$, hence is given by a binary quadratic form up to scale. Dividing out its square of the maximal ideal gives the unique noncurvilinear quotient of length three. Any other choice divides by a line in the socle and gives a curvilinear quotient. There is at most one parameter of flags over the length-four algebra.

For a fixed length-five algebra with socle dimension $s$, the extensions to length six at the origin form $\PP^s$. Indeed the space of minimal generators of its ideal has dimension $s+1$, by the two-variable Koszul resolution, and one chooses a one-dimensional quotient of this space.

For Hilbert function $(1,2,1,1)$, multiplication into the second graded piece has rank one as a binary form. Indeed its product with a nonzero linear functional is a symmetric cubic tensor, by associativity. Choose coordinates with $Y$ in the radical. Then $X^3$ spans the last piece, and
\[
 XY=\lambda X^3,\qquad Y^2=\mu X^3,\qquad X^4=0.
\]
The radical direction and the two scalars give at most three parameters. If $\mu\ne0$, then $s=1$. If $\mu=0$, then $s=2$, and the algebras vary in at most two parameters. Only the line spanned by $X^3$ in the socle can give a noncurvilinear quotient of length four. In both cases there is at most one parameter of flags below the length-five algebra. Thus the dimension through length six is at most five in these cases, as it is in the curvilinear case.

For Hilbert function $(1,2,2)$ we have $I_5=T+\m^3$, with two parameters and $s=2$. The length-four quotients form a line of binary quadratic forms in the projective plane. Only finitely many have rank one, since the rank-one conic contains no line. For a rank-two form the length-three quotient is forced to be the one with ideal $\m^2$. The rank-one choices contribute at most $2+0+1+2=5$ dimensions at length six. The other flags give the dense open of \eqref{eq:Z} of dimension $2+1+1+2=6$. These counts also give the length-five bound.
\end{proof}

\begin{lemma}\label{l:flag}
For $n\le6$ the scheme $\FF_n$ is an integral normal local complete intersection of dimension $2n$. With $D=qt=\det V$ as a character, one has
\[
 \omega_{\FF_n}=D^n L_n^{-1},\qquad
 \LL=\bigotimes_{j=2}^n L_j^{\alpha_j},\qquad
 \Gamma(\FF_n,\LL)= I_w,\qquad H^i(\FF_n,\LL)=0\quad(i>0).
\]
\end{lemma}
\begin{proof}
Use two lower triangular matrices and a cyclic vector, modulo invertible lower triangular changes of basis. The quotient before commutation is smooth. On each word chart, choose words applied to the vector giving bases of all successive quotients. Lower triangular row reduction puts the columns uniquely in upper unitriangular form. The $\binom n2$ strictly lower commutator equations leave expected dimension $2n$.

A cluster of size $h$ costs at least $2h-2-f_h$ dimensions, where $f_h$ is the dimension in Lemma~\ref{l:dim}. The costs add because distinct support points separate by primary decomposition. This leaves the distinct locus as the only possible dense stratum of a component. The equations have the expected codimension, and the distinct locus is smooth and irreducible. Thus the scheme is integral and Cohen--Macaulay. In codimension one the only collision is a simple double point. Locally it records the line of the two differences, hence is their blowup. This gives normality by Serre's criterion.

Trivialize each determinant by ordered evaluation over distinct points. On the exceptional divisor for $i<j$, a frame of $L_k$ has order one when $k\ge j$ and zero otherwise. This follows by taking the local basis $1,X$ in the chart with slope $(y_j-y_i)/(x_j-x_i)$. The canonical divisor of the blowup has coefficient one. These computations give the canonical bundle with its indicated character and the section formula by normality. Indeed a section is a polynomial off codimension two downstairs, and the divisorial requirements are precisely the pair powers.

For six points we give the vanishing argument here, so that the counterexample can be read independently of the higher ranks. Forgetting the shorter quotients gives a proper birational map to Haiman's isospectral Hilbert scheme \cite{Hai}. The map is an isomorphism through codimension one on both sides, by the same dimension count and surjectivity. Hence it is crepant, since the target is Gorenstein. Scala \cite[Theorem 2.12]{Sc} proves canonicity through five points. At six, the calculation below gives a log canonical threshold strictly greater than one for the big diagonal. This implies canonicity by \cite[Corollary 2.3 and Remark 2.4]{Sc}. Now $\LL\otimes\omega_{\FF_n}^{-1}$ is relatively nef, since each determinant is generated by monomial frames, and relatively big since the map to the affine base is birational. Relative Kawamata--Viehweg vanishing for the klt variety $\FF_n$ applies.

For the threshold, translate the sixth point to zero. Write $[M]$ for the five-row evaluation determinant on a list of five monomials and use
\[
 F=[X,Y,X^2,XY,Y^2]^4[X,Y,X^2,Y^2,X^2Y]^2,\qquad P=F(X,Y)F(Y,X).
\]
Each determinant belongs to the relative diagonal ideal by adjoining the constant column before translation. The coefficient of $\prod_{i=1}^5(x_i y_i)^{10}$ in $P$ is $4$ modulo $11$. To reproduce it, expand the first six factors, dropping any exponent above ten. Store the coefficient sum over each orbit of row permutations in sorted order, with sorting signs at odd steps and zero on repeated rows at odd steps. Starting with the zero exponent vector, add the five exponent pairs of each factor in all $120$ orders with their signs. At the end let $a(v)$ be the orbit sum and $v'$ the sorted complement to ten with the coordinates exchanged. The coefficient is $\sum_v a(v)a(v')/|\mathrm{Orb}(v)|$. The nonzero orbit counts are $1,69,366,3619,22440,93113$ after the respective steps. The calculation is implemented in \texttt{residue.py}.

Total degree forces the same monomial in each successive base-eleven digit of the target in $P^{1+11+\cdots+11^{e-1}}$, starting with the lowest digit. Thus the $12(11^e-1)/10$ power of the ideal of the determinants survives modulo the $11^e$-th powers of the variables. Zhu's comparison \cite[Corollary 4.2]{Zhu} gives threshold at least $12/10$ at the origin, hence globally by dilation. Passing to the larger diagonal ideal preserves that lower bound.
\end{proof}

\section{The first Tor group}\label{sec:tor}
Let $Y_0$ be the scheme cut out by the $y_i$ on $\FF_n$ and let $\mathcal K$ be their Koszul complex. Write $\mathcal H_i$ for its homology sheaves, with a Koszul generator of weight $t$.
A cluster of size $h$ in $Y_0$ contributes at most $1+f_h$ dimensions, allowing a point on the horizontal axis. For $n\le5$ the equations are regular. At six, $Y_0$ has a unique component of dimension seven, with reduction
\[
 Z_0=\A^1\times Z,
\]
by horizontal translation. Its other components have dimension at most six. Thus the grade is five, and $\mathcal H_i=0$ for $i>1$. The only possible contribution of total homological degree one in the hypercohomology spectral sequence is $H^0(\mathcal H_1\otimes\LL)$, with no higher differential in or out. Acyclicity in Lemma~\ref{l:flag} therefore gives
\begin{equation}\label{eq:edge}
 \Tor_1^S(I_w,\C)=\Gamma(\FF_6,\mathcal H_1\otimes\LL),\qquad \Tor_i^S(I_w,\C)=0\quad(i>1).
\end{equation}
Through five all positive Tor vanishes. Lifting bases modulo the variables successively gives a graded minimal resolution over $S$ because the total degrees are bounded below.

\subsection*{Why the reduction detects every failure}
Write $Y'$ for the scheme-theoretic closure of the localization of $Y_0$ at the generic point of $Z_0$, and $\NN$ for its nilradical. Koszul self-duality gives
\begin{equation}\label{eq:dual}
 \mathcal H_1=t^6\,\Ext^5_{\FF_6}(\OO_{Y_0},\OO_{\FF_6})
              = t^6\,\Ext^5_{\FF_6}(\OO_{Y'},\OO_{\FF_6}).
\end{equation}
Indeed the spectral sequence dualizing the Koszul complex has only $\Ext^5(\mathcal H_0,\OO)$ in total degree five since the positive homology is supported in codimension at least five. The kernel of $\OO_{Y_0}\to\OO_{Y'}$ is supported in codimension at least six, giving the second equality.

At a generic flag the horizontal differences generate $\NN$ and $\NN^2=0$. We prove this and compute the double dual in Lemma~\ref{l:nil} below. In particular $\NN^2=0$ on $Y'$ by its definition, and $\NN$ is a torsion-free sheaf of rank one on $Z_0$. Applying $\Ext^5$ to the reduction sequence and using duality for the smooth $Z_0$ gives
\begin{equation}\label{eq:two}
 0\longrightarrow \mathcal S\longrightarrow
 \mathcal H_1\otimes\LL\longrightarrow
 \mathcal S\otimes\NN^\vee\longrightarrow0,\qquad
 \mathcal S=t^6\omega_{Z_0}\otimes\omega_{\FF_6}^{-1}|_{Z_0}\otimes\LL|_{Z_0}.
\end{equation}
For this calculation $\Ext^6(\OO_{Z_0},\omega_{\FF_6})=0$ and $\Ext^5(\NN,\omega_{\FF_6})=\Hom_{Z_0}(\NN,\omega_{Z_0})$ by closed immersion duality. Multiplication by a horizontal difference on a lift of a section of the last term evaluates the homomorphism on that difference. This follows by functoriality from the factorization of multiplication through $\OO_{Z_0}\to\NN$. Thus the first term consists precisely of the sections killed by all horizontal differences. Every nonzero global section either lies there or has a nonzero multiple there.

\subsection*{The degrees on the three fibres}
On $Z$ the five lines $L_j$ are
\[
 A,\quad D,\quad DB,\quad D^4 T^{-1},\quad D^4 T^{-1}C.
\]
For example $\det Q=D^3T^{-1}$ and $\det E=D^5T^{-1}$. The formula for the canonical bundle of a projective bundle gives
\[
 \omega_Z=D^6 T A^{-2}B^{-2}C^{-3}.
\]
Indeed the base contributes $D^{-3}T^3$, and the three fibre determinants are $D,\det Q,\det E$. Include the factor $q$ for the moving horizontal point. With
\[
 m=\alpha_5+\alpha_6,\qquad \chi=q^{-5}D^{10+\alpha_3+\alpha_4+4m}
\]
we obtain
\begin{equation}\label{eq:S}
 \mathcal S=\chi\, T^{-m} A^{\alpha_2-2} B^{\alpha_4-2} C^{\alpha_6-2}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:B}]\phantomsection\label{pr:B}
A negative fibre exponent in \eqref{eq:S} kills every section. If the three exponents are nonnegative, group the $C$ factors as $(CT^{-1})^{\alpha_6-2}$, leaving $T^{-(\alpha_5+2)}$. All factors now have sections nonzero at a general flag. Indeed $A,B,T^{-1}$ are generated and $T\to E\to C$ gives the needed section of $CT^{-1}$. Equations \eqref{eq:edge} and \eqref{eq:two} prove the criterion.

For Laurent inversion put $u_i=x_i-x_1$ for $i>1$. Each ideal before inversion is the extension of an ideal in $u_i,y_j$ by a free polynomial variable $x_1$. Over $\C[u_2,\ldots,u_n]$, adjoining $x_1$ and inverting $g=x_1\prod_{i>1}(x_1+u_i)$ gives a free module with basis $x_1^i$ for $i\ge0$ and $x_1^i/g^j$ for $0\le i<n,\ j\ge1$, by monic division. Thus both versions have the same projective dimension over $S$.
\end{proof}

\subsection*{The character}
For $r,b,c\ge0$ put
\[
 F_m(r,b,c)=\ch H^0\big(\PP(U^*), T^{-m}\otimes
 \Sym^r V\otimes\Sym^b Q\otimes\Sym^c E\big)
\]
and set $F_m=0$ if any argument is negative.
\begin{thm}\label{th:C}
For $n=6$, with $r=\alpha_2-2,\ b=\alpha_4-2,\ c=\alpha_6-2$,
\begin{equation}\label{eq:tor}
 \ch\Tor_1^S(I_w,\C)=
 \frac{\chi}{1-q}\left(F_m(r,b,c)+q^3t^5 F_m(r-2,b-2,c-1)\right).
\end{equation}
In particular this expression is the full difference
$\ch(I_w/(y)I_w)-(1-t)^6\ch I_w$.
\end{thm}
\begin{proof}\phantomsection\label{pr:C}
Lemma~\ref{l:nil} gives $\NN^\vee=q^3t^5 A^{-2}B^{-2}C^{-1}$. For nonnegative $r,b,c$, push \eqref{eq:S} along the projective bundles. Higher images vanish and the sections are the stated ones, tensored with the translation polynomial ring. To see vanishing of higher cohomology on the base, expand $\Sym^c E$ by the power $i$ of $T$. Use the symmetric power resolutions for $Q$ and $W$, whose defining kernels are $T$ and $VT$. The terms in resolution degree $l+k$ are constant spaces tensored with $\OO(m-i-l-k)$, with $l\le1$, $k\le2$. Since $m-i\ge2$, all are acyclic. This proves surjectivity on sections in \eqref{eq:two}. The same argument applies to the second term of \eqref{eq:tor} when present. The negative cases follow from the fibre restrictions. The last assertion is the Koszul Euler identity.

For nonnegative arguments in this range, with negative symmetric powers interpreted as zero,\begingroup\small
\[
 F_m(r,b,c)=\ch\left[
 \Sym^r V\sum_{i=0}^c\sum_{l=0}^1\sum_{k=0}^2(-1)^{l+k}
 \Sym^{b-l} U\,\Sym^{c-i-k}(\Sym^3 V)\,
 \bigwedge^k V\,\Sym^{m-i-l-k} U^*\right].
\]
\endgroup At $(2,0,2,0,2)$ in the $\alpha$ coordinates only $\Sym^2 U^*$ remains, giving \eqref{eq:small}. At $(6,3,6,2,3)$ the two terms have ranks $2675$ and $243$ over the translation polynomial ring. Their contributions in bidegree $(27,50)$ are three and one. The program \texttt{character.py} also computes the characters by localization on the $36$ fixed points of $Z$.
\end{proof}

\section{The scheme at the generic collision}\label{sec:double}
\begin{lemma}\label{l:nil}
The scheme $Y'$ is generically a double structure on $Z_0$. Its nilradical is generated in codimension one on $Z_0$ by $x_3-x_2$ and $x_5-x_4$, with
\[
 \NN^{\vee\vee}=q^{-3}t^{-5} A^2 B^2 C.
\]
\end{lemma}
\begin{proof}
Translate $x_1$ to zero. On the word chart with basis
\[
 1,\quad Y,\quad X,\quad Y^2,\quad XY,\quad Y^3
\]
at successive lengths, write the two multiplication matrices in lower triangular form with cyclic vector the first coordinate vector. Use the unique frame making the displayed columns upper unitriangular. Denote the entries of the matrices by $M_{ji},N_{ji}$, respectively. Put $p_i=x_{i+1}-x_i$. All vertical diagonal entries are zero. On the open set where $N_{43}N_{65}\ne0$, the three adjacent commutators at $21,43,65$ give $p_1=p_3=p_5=0$. The same equalities hold everywhere on $Y'$ by schematic density. They hold by definition on the punctual fibre with all $x_i=0$.
Set $p=p_2$, $p'=p_4$. With these three equalities imposed the diagonal of $M$ is $(0,0,p,p,p+p',p+p')$.

The following chart calculation keeps both the horizontal differences $p,p'$ and the two coefficients $\tau,u$ that can deform the punctual flag. Use the symbols
\[
 \ell=c-a,\quad h=f-c,\quad b_0=d-ac,\quad e_0=e-2a,\quad
 g=b_0+h(e-a)-(f-\tau w)\ell.
\]
Here $w$ denotes a chart coordinate only. The strictly lower entries are
\[
\begin{array}{c|rrrrrrrrrrr}
 ji&21&31&32&42&43&52&53&54&63&64&65\\\hline
 M_{ji}&a&1&a\tau&c&b_0&1&e-a&cu-e_0\tau&w&f-\tau w&g\\
 N_{ji}&1&0&\tau&1&\ell&0&1&u&0&1&h
\end{array}
\]
and all others vanish. To recover the table, $Y,X$ give the first columns, $Y^2,XY$ give the second columns below row three and $Y^3$ fixes $N_{64}=1$. Commutation in column one fixes $M_{32},N_{43},N_{53},N_{63}$. Use $52,62,63$ successively to determine $M_{54},N_{65},M_{65}$, taking $f=M_{64}+\tau w$. These eliminations use no division. Direct multiplication leaves exactly
\begin{align}
 p+P\tau=0,\qquad &p'-Q_0 u-\ell e_0\tau=0,\qquad
 p'-W_0 u+h e_0\tau=0,\qquad p\tau=p'u=0,\label{eq:rels}\\
 P=d-2ac+a^2,\qquad &Q_0=d-c^2,\qquad W_0=hc-g.\notag
\end{align}
Put $H=Q_0-W_0$ and $K=\ell W_0+Q_0 h$. On the dense open where $P,H$ are units, the equations reduce to
\[
 \tau^2=0,\qquad u=-\frac{(\ell+h)e_0}{H}\tau,\qquad
 p=-P\tau,\qquad p'=-\frac{e_0K}{H}\tau.
\]
In formulas multiplied by $\tau$ we may evaluate $H,K$ at $\tau=0$. Conversely these expressions solve every equation, leaving $a,c,d,e,f,w$ free. This proves the generic length two assertion. In particular the nilradical has square zero and contains no torsion over the reduction, since a section vanishing at its generic point is zero on $Y'$.

\smallskip
\noindent\emph{Generation along divisors.}
Setting $p=p'=0$ in \eqref{eq:rels} gives a linear system on $\tau,u$ with coefficients in the local ring. Modulo the reduction its maximal minors, up to signs, are $P Q_0,P W_0,e_0K$. They have no common divisor on the chart. Indeed on the reduction
\[
 H=2d-ec+(e-2c)f,\quad
 W_0=(2c-e)f-c^2-d+ec.
\]
The polynomials $Q_0,W_0$ are relatively prime, and $P$ is irreducible and does not divide $e_0K$ (take $c=e=1,d=f=2$ and $P=0$). Thus outside codimension two the punctual fibre is reduced along $Z$ on this chart. For this step one can change both plane coordinates because all horizontal and vertical differences have been set to zero. Such charts cover the complement of the locus $W\to C$ zero, of codimension two. In fact a general $Y$ has nonzero images of $Y,Y^2,Y^3$ in $A,B,C$, and $YV$ maps isomorphically to $Q$ when the quadratic spanning $T$ is not divisible by $Y$. A complementary $X$ then gives the chart. This proves that imposing $p,p'$ on $Y'$ gives the reduction at every codimension-one point, as required.

\smallskip
\noindent\emph{The line determined by the ratio.}
On the reduction the two generators have ratio
\[
                         p:p'=PH:e_0K.
\]
Let $A_X,A_Y$ denote the images of the two linear forms in $A$, and use subscripts on $B,C$ for images of quadratics and cubics. Define
\[
 U_1=B_{X^2} A_Y^2-2B_{XY}A_X A_Y+B_{Y^2}A_X^2,\qquad
 U_2=B_{X^2} C_{Y^3}-2 B_{XY} C_{XY^2}+B_{Y^2} C_{X^2Y}.
\]
Then $U_1U_2$ and $A_Y^2 B_{Y^2}^2 C_{Y^3}e_0 K$ are sections of $A^2 B^2 C$ with the displayed ratio. To check regularity, in the chart they use
\[
 a=A_X/A_Y,\quad (c,d)=(B_{XY},B_{X^2})/B_{Y^2},\quad
 (f,z)=(C_{XY^2},C_{X^2Y})/C_{Y^3}.
\]
The relation spanning $T$ is $X^2-eXY-(d-ec)Y^2$, so $z=ef+d-ec$. Here
$K=(d-ac)(f-c)-(c-a)(z-cf)$.
The only possible pole after clearing the three displayed denominators is the simple pole of $e$ when the $X^2$ coefficient of $T$ is zero. There $f=c,z=c^2$ generically, so $K$ vanishes and the pole cancels.

The sections have no common divisor. On the chart the two irreducible factors $P,H$ of the first are prime to $e_0K$. For $H$ take $c=e=1,d=2,f=3,a=0$. At the four boundary divisors one checks that $U_1U_2$ is generically nonzero. For $A_Y=0$ the first factor becomes $B_{Y^2} A_X^2$. For $B_{Y^2}=0$ normalize $B_{XY}=1$ and write $T=\langle X^2-eXY-rY^2\rangle$. The two factors, with the remaining denominators normalized, become $e-2a,e-2f$. For $C_{Y^3}=0$ normalize $C_{XY^2}=1$ and $U_2$ becomes $e-2c$. For the last divisor use $T=\langle XY\rangle$ with $d\ne0$ and $a=0$. These checks cover divisors since each vanishing condition cuts a hyperplane in the relevant projective fibre wherever the defining vector is nonzero, and its zero vector occurs in codimension at least two.

The ratio and generation in codimension one now identify the double dual with this line up to a character. The section $U_1U_2$ has weight $q^4t^5$, while $p$ has weight $q$. This gives the stated twist.
\end{proof}
\section{What passes to a larger fibre}\label{sec:pass}
Let $\gamma=\diag(a_1,\ldots,a_n)$ be any split regular integral diagonal, with $a_i\in\C[[z]]$ distinct. Put $d_{ij}=\ord_z(a_i-a_j)$. The diagonal torus is now denoted by $T_0$. Use shifted equivariant Borel--Moore homology
\[
 M_\gamma=H_*^{T_0}(X_\gamma),\qquad S=H^*(BT_0)=\C[y_1,\ldots,y_n],\qquad |y_i|=-2
\]
in homological grading. The horizontal variables $x_i$ now act by translations by cocharacters and have homological degree zero. For a block $B$ of indices denote the restricted diagonal and polynomial ring by $\gamma_B,S_B$.

\begin{thm}\label{th:D}
For split regular integral diagonals the following conditions are equivalent.
\[
 H_*(X_\gamma)\ \text{is pure},\qquad H_{\rm odd}(X_\gamma)=0,\qquad
 M_\gamma\ \text{is free over }S .
\]
For a prime $\p$ of $S$, let $\pi(\p)$ group indices with $y_i-y_j\in\p$. Then
\begin{equation}\label{eq:pd}
 \pd_{S_\p}(M_\gamma)_\p =
 \sum_{B\in\pi(\p)} \pd_{S_B} M_{\gamma_B}.
\end{equation}
The same formula holds for the intersection of the pair powers of orders $d_{ij}$, with or without Laurent inversion. In particular impurity passes from any sublist to the whole diagonal.
\end{thm}

\begin{proof}\phantomsection\label{pr:D}
Use projective torus-invariant stages as in \cite[\S5.2]{GKM}. Their dimensions are bounded. Over $B_N=(\PP^N)^n$ of dimension $b$ the finite mixed-space homology, shifted down by $2b$ and Tate adjusted, has spectral sequence with terms
$H^p(B_N)\otimes H_j(X_\gamma)$ in degree $j-p$ after taking the exact direct limit in the stages. This is the base-dual indexing of \cite[\S2]{GKM}. Differentials of length $l$ go to $(p+l,j+l-1)$. If homology is pure the weights $p-j$ differ by one across each differential. If it is even, parity suffices. Thus in either case the sequence collapses. Stability in each shifted degree follows from bounded $j$ and Gysin transition on the base, which gives restriction on its cohomology. The associated graded is $S\otimes H_*(X_\gamma)$ under cap product. Lifting a basis from filtration zero gives a free basis since the filtration in each degree is finite.

Conversely freeness gives injectivity into the localization of the fixed point module. The fixed points are the cocharacter lattice, so that the localized module is even and Tate of weight $-i$ in homological degree $i$. More precisely, clear root denominators on each class. The fixed point pushforward and multiplication by characters preserve mixed structures with the degree shifts and Tate twists. After localization the map is an isomorphism by torus localization, hence strictness gives the same purity for the embedded module. This argument takes place in filtered direct limits of mixed Hodge structures, with localization itself a direct limit of Tate-adjusted multiplications.

To forget one torus coordinate $y$, with remaining torus $T'$, the Gysin sequence gives
\begin{equation}\label{eq:gysin}
 M_{i+2}\xrightarrow{y} M_i\longrightarrow H_i^{T'}(X_\gamma)
 \longrightarrow M_{i+1}\xrightarrow{y} M_{i-1},
\end{equation}
suppressing Tate twists. This is the complement of zero in the character line bundle on the finite mixed spaces, followed by stabilization and the direct limit. The complement models the subgroup with one less parameter. When $y$ is regular the middle group is the quotient in degree $i$, with its induced weight filtration. Successively dividing a free module by the coordinates proves purity and evenness.

For \eqref{eq:pd}, use the subtorus with a common value on each block and independent values on different blocks. Its fixed lattices split as sums along the blocks, by the weight decomposition. After localization at $\p$ only these lattices remain. Indeed the stabilizer of any lattice is the group of units of its algebra of constant diagonal endomorphisms preserving the lattice. This unital subalgebra of $\C^n$ consists of functions constant on blocks of a partition. Thus outside the indicated fixed locus some difference outside $\p$ vanishes on the stabilizer. Torus localization on finite stages and the external product formula give
\[
 (M_\gamma)_\p\simeq\left(\bigotimes_{B\in\pi(\p)} M_{\gamma_B}\right)_\p.
\]
Finite-stage products are cofinal here, as one can bound all lattices between two scalar translates of the standard lattice.

The scalar torus on each block acts trivially. The block module is therefore extended by a free polynomial coordinate from the ring of internal differences. Over this smaller ring a graded free resolution with all differentials in the homogeneous maximal ideal exists by lifting bases, since homological degrees are bounded above. Its length is the projective dimension, finite by the global dimension theorem. Tensor the resolutions over $\C$ and extend by the scalar variables. All differential entries vanish over the residue field of $\p$, so the last nonzero degree is the sum. For the ideals one simply inverts the interblock vertical differences. The intersection in independent sets of variables is the external product, and translation in each vertical block gives the same resolution argument with the sign of degrees reversed. For Laurent ideals use the monic division argument in Theorem~\ref{th:B}. Choosing the prime generated by differences within any prescribed sublist proves the final assertion.
\end{proof}

\subsection*{Forbidden sublists}
There are infinitely many minimal bad lists if containment means literal deletion. For the ideals, add $7h$ to every entry of $(6,6,4,4,2,2)$ for $h\ge0$. Each list is bad by Theorem~\ref{th:B}, and each proper sublist is good. For the fibres choose one inclusion-minimal impure subdiagonal in each translated example of Theorem~\ref{th:A}. Their sets of valuations are disjoint, and each minimal example has size five or six. The argument works as well for lists defined by the existence of an impure realization, by minimizing among sublists with this property.

A different question concerns lower bounds on the gaps. Consider any failure property of lists which passes to superlists, depends only on $(w_2,\dots,w_n)$ and persists on increasing any single $\alpha_j$ for $j\ge2$. Then failure is equivalent to satisfying one of finitely many conditions, each specifying a sublist and lower bounds on its gaps including the last entry. Indeed the words $(\alpha_2,\ldots,\alpha_n)$ are well-quasi-ordered by subsequence with coordinatewise domination by Higman's lemma \cite{Hig}. If $\alpha_j$ is matched at position $i_j$ in a larger word, select entries $1,i_2,\ldots,i_n$ in the larger list. Their successive gaps from the second entry onward sum over intervals starting at the matched positions, so they dominate the required gaps. Hence failure is upward closed for the word order and finitely based. Each minimal word gives a sufficient template by the assumed persistence and passage to superlists. Theorem~\ref{th:B} gives this persistence for six-point nonfreeness. The general monotonicity assumption is open here.

The frequency of failure depends on the parameters that vary. For fixed $n\ge6$, sample the $n$ positive exponents independently and uniformly up to $N$, then order them. With probability at least $1-51/N$ the first six draws exceed one and all their pairwise differences have absolute value at least two. This follows by the union bound, and these six suffice for Theorem~\ref{th:A}. In the space of diagonal jets with zero constant terms, on the other hand, distinct linear coefficients give a dense open subset with all root valuations equal to one, where purity holds \cite{eq}.

\subsection*{The comparison before assuming freeness}
Let $I_d^\times=\bigcap_{i<j} P_{ij}^{d_{ij}}R[(x_1\cdots x_n)^{-1}]$, $\Delta=\prod_{i<j}(y_i-y_j)^{d_{ij}}$ and $d=\sum_{i<j}d_{ij}$ when written as a scalar. From the inverse to fixed point pushforward over $\operatorname{Frac}(S)$, followed by multiplication by $\Delta$, we obtain
\begin{equation}\label{eq:def}
 0\longrightarrow K_\gamma\longrightarrow M_\gamma
 \xrightarrow{\ \rho_\gamma\ } I_d^\times
 \longrightarrow C_\gamma\longrightarrow0 .
\end{equation}
Here we grade the target by giving vertical degree $b$ homological degree $2(d-b)$.
\begin{prop}\label{p:codim}
The kernel is the $S$-torsion. Both $K_\gamma$ and $C_\gamma$ vanish upon localization at primes whose blocks all have size at most four. If $M_\gamma$ is free, $\rho_\gamma$ is an isomorphism.
\end{prop}
\begin{proof}
At height one the only nontrivial block possible is a single pair. Subtract an integral scalar from that block and divide by a unit, giving $\diag(z^{d_{ij}},0)$ with unchanged fixed point labels. Kivinen's equal-valuation calculation \cite[Theorem 3.15]{Ki} applies after adding a common scalar multiple of $z^{d_{ij}}$ to give two distinct nonzero leading coefficients. It gives precisely the pair power after scaling. Valuation zero is the split discrete case. Away from root primes the image locally is the whole Laurent ring.
Intersect the height-one images in $\operatorname{Frac}(S)[x_1^{\pm1},\ldots,x_n^{\pm1}]$. This intersection is $I_d^\times$, by coefficientwise normality and primariness of a pair power with contraction $(y_i-y_j)^{d_{ij}}$. This proves the map is defined and identifies its kernel. A free module is recovered by intersecting its height-one localizations, by taking coordinates in a basis. This is Turner's argument \cite[Theorem 3.1]{T}.

For blocks through size four, Chen's affine paving \cite{Ch4} gives purity at size four and the smaller cases also follow by restriction from four using Theorem~\ref{th:D}. Thus the map is an isomorphism on each such block. The localized product in \eqref{eq:pd} respects fixed point pushforward and interblock factors in $\Delta$ are units. This proves the support assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:A}]\phantomsection\label{pr:A}
On six entries $d_{ij}=v_j$ for $i<j$. Theorem~\ref{th:B} and Proposition~\ref{p:codim} exclude freeness of equivariant homology. Apply Theorem~\ref{th:D}. For the braid on all entries, Theorems~\ref{th:B} and \ref{th:D} give nonfreeness of $I_w$. Even homological support in Hochschild degree zero would imply freeness of this ideal by \cite[Theorem 1.3]{T4}, reversing the list. This proves the result. The link is algebraic, since the graphs $Y=c_iX^{w_i}$ on a small circle of $X$ rotate in nested discs by the successive full twists.
\end{proof}

The same affine obstruction applies to higher terms in the diagonal entries as long as the six internal orders are unchanged. The same six orders give counterexamples in every connected reductive group with a Levi subgroup of semisimple type $A_5$. Indeed for a Levi with semisimple part of type $A_5^r$, localize at the ideal of characters vanishing on the connected Levi centre. Its fixed locus is the Levi fibre, as seen on the affine root cells. The neutral component after a central isogeny gives the product of the trace-free six-branch fibres and the central torus factor. Passing from $\GL_6$ to $\mathrm{SL}_6$ only removes translates of the determinant-zero component and one free torus parameter. Tensoring the nonzero first Tor groups at the internal origins thus gives projective dimension at least $r$, as in \eqref{eq:pd}. This includes single blocks in $E_6,E_7,E_8$.

The argument with two strands at a time applies to every pure braid with the prescribed pairwise linking numbers on a six-strand block.
\begin{cor}\label{c:braid}
Suppose a pure braid contains $r\ge1$ disjoint sets of six strands, each ordered with linking numbers $d_{ij}=v_j$ for $i<j$ satisfying \eqref{eq:test}. Then its Hochschild-degree-zero $y$-ified homology has projective dimension at least $r$ over $S$ and its ordinary triply graded homology has odd homological degree at Hochschild degree zero. For split diagonals with the same internal orders, $\pd_S M_\gamma\ge r$.
\end{cor}
\begin{proof}
For a single block invert all vertical differences. The splitting equivalences of Gorsky and Hogancamp \cite[Theorem 1.14]{GH} identify the degree-zero part with the polynomial module of the unlink. At a root prime keep the two corresponding strands together. Their subbraid is the full twist to power $d_{ij}$, giving the pair power by \cite[Theorem 1.5]{GH}. The two generic identifications differ by a unit over $\operatorname{Frac}(S)[x_1,\ldots,x_6]$, hence by a scalar. Correct its orders at the root primes simultaneously by a product of powers of vertical differences. Freeness would now identify the module with the intersection by the same basis argument, contradicting Theorem~\ref{th:B}.

Separate the blocks by inverting the interblock differences. In the pure braid normalization Hochschild degrees are nonnegative, so the degree-zero part is the tensor product of the degree-zero parts. The crossing complexes depend only on differences of the parameters \cite[\S\S2--4]{GH}, and the homological grading is bounded below with $y_i$ of degree two. The minimal resolution argument of \eqref{eq:pd} now gives the bound. The parity implication of \cite[Theorem 1.17]{GH} applies in each Hochschild degree since the deformation preserves that grading. The affine assertion follows from \eqref{eq:pd}.
\end{proof}

\subsection*{The comparison with Quot schemes}
\begin{cor}\label{c:KT}
For every list in Theorem~\ref{th:A}, let $f=\prod_i(Y-c_i X^{w_i})$. Kivinen and Trinh's KhR-vs-Quot conjecture \cite[Conjecture 4]{KT} fails for $f$, already at $a=0$. Consequently their unflagged Hilb-vs-Quot conjecture and the lowest Hochschild degree of the Oblomkov--Rasmussen--Shende conjecture cannot both hold for this germ.
\end{cor}
\begin{proof}\phantomsection\label{pr:KT}
Use the notation of \cite[\S1.4 and Appendix A]{KT}, with $(I,J,K)$ the Hochschild, internal and homological degrees. The braid is pure with even writhe $e=2\sum_{i<j}w_j$. The internal degrees $J$ at $I=0$ are even. Indeed the coefficient variables have degree two and both terms of each positive Rouquier generator, $B_i\to S(1)$, have odd internal parity \cite[\S2.1]{GH}. The tensor product has even internal parity and Hochschild degree zero takes a graded subspace. To see the parity conclusion of Theorem~\ref{th:A} directly in this convention, even support in $K$ would make the degree-zero $y$-ified module free by the parity argument in Corollary~\ref{c:braid}. Thus some $K$ is odd.

The proposed identity at $a=0$, written using the substitution of \cite[Appendix A.4]{KT}, is
\begin{equation}\label{eq:KT}
 \sum_{J,K}\dim\HHH^{0,J,K}(\overline T_\beta)\,
 q^{(J+K)/2}t^{e-K}
 \;=\;\sum_{l\ge0}q^l \chi(\operatorname{Quot}^{l}_{R_f}(\widetilde R_f),t).
\end{equation}
Here $R_f$ is the completed curve ring, $\widetilde R_f$ its normalization, and $\chi$ the virtual weight polynomial. Indeed $\Psi(0,-)$ pairs with $s_{(n)}=h_n$, giving the unflagged series. In the ring allowing $q^{1/2}$ the left side has a nonzero term of strictly half-integral $q$-degree with no cancellation. The right side has integral $q$-degrees.

For the last assertion \cite[(1.5)]{KT} at $a=0$ reads
$\overline X_f(0,q,qt^2)=\operatorname{Hilb}(q,t)$. Conjecture~1 there gives
$\operatorname{Hilb}(q,t)=\operatorname{Quot}(q,q^{1/2}t)$. Together they give \eqref{eq:KT} by replacing $t$ with $q^{-1/2}t$. The extra factor $q$ in $qt^2$ makes the $q$-degrees integral for the first identity alone.
\end{proof}
One further test concerns that first identity by itself. It would require every $\dim\HHH^{0,J,K}(\overline T_\beta)$ with $K$ odd to be even. Indeed the exponents on the link side are $((J+e)/2,e-K)$ and determine $(J,K)$. Every odd-weight coefficient of a virtual weight polynomial is even by Hodge symmetry. The existence of an odd homological degree alone leaves this multiplicity test open.

\section{Finite projective examples}\label{sec:finite}
Write $\widetilde R=\C[[z]]^n$, $R_\gamma=\C[[z]][\gamma]\subset\widetilde R$, using the embedding $\gamma\mapsto(a_1,\ldots,a_n)$. This is the completed local plane curve ring
\[
 \C[[z,Y]]\big/\left(\prod_{i=1}^n(Y-a_i(z))\right)
\]
when all $a_i(0)=0$, and $\widetilde R$ is its normalization. At arbitrary integral orders we use the corresponding finite semilocal algebra over $\C[[z]]$. For $B=R_\gamma$ or $\widetilde R$, put
\[
  X_B(k)=\{L\subset B:\ \gamma L\subset L,\ \dim_{\C}(B/L)=k\}
\]
where $L$ is a lattice over $\C[[z]]$. These are projective, since $z^k B\subset L$. For a local ring these are the punctual Hilbert scheme and the Quot scheme of the normalization respectively, taken on reduced spaces for homology.

\begin{thm}\label{th:E}
If a split regular integral fibre $X_\gamma$ is impure, then for both choices of $B$, every sufficiently large $k$ gives an impure $X_B(k)$ with nonzero odd homology. In fact a fixed odd degree and a fixed graded piece of weight different from minus its homological degree persist. More generally, any finite-dimensional collection of weight-graded homology classes in one determinant component of $X_\gamma$ is realized by independent classes in all sufficiently large lengths whenever the original classes are independent.
\end{thm}
\begin{proof}\phantomsection\label{pr:E}
Choose finitely many independent classes in weight-graded homology in one determinant component, including an odd class and a class of weight different from minus its homological degree. These exist by Theorem~\ref{th:D}, since diagonal translations identify the components. Strictness and exactness of the direct limit give representatives on a common projective stage. Bound all its lattices above by $z^{-N}\widetilde R$ and choose $c$ with $z^c\widetilde R\subset B$.

For any integers $s_i\ge c+N$, translation by $\diag(z^{s_i})$ maps the stage into $X_B(k)$ with
\[
 k=\operatorname{valdet}(L)-\operatorname{valdet}(B)+\sum s_i ,
\]
where $\operatorname{valdet}$ is the valuation of the determinant of a lattice basis. The first difference is constant on the stage. Varying just $s_1$ gives every sufficiently large $k$. After inclusion back into $X_\gamma$ the map is a translation of the original stage, hence preserves the independence of the chosen classes and their weights. They must already be independent on $X_B(k)$.
\end{proof}

For the example in Theorem~\ref{th:A}, this excludes an affine paving in both truncations for every sufficiently large length. In the notation of \cite{Ch}, they are the two truncations raised by Laumon and Waldspurger. There is also a consequence for the stable quotient, with a distinct quantifier.
\begin{cor}\label{c:chen}
Among the six branches of the example there is a subcollection of five or six for which the $\xi$-stable quotient of the neutral component by the split centralizer torus is impure in the setting of Chen's Theorem~1. Some intermediate-extension stalk in his Corollary~2 fails the prescribed weight.
\end{cor}
\begin{proof}
Choose an inclusion-minimal impure subcollection. Its size is five or six by \cite{Ch4} and Theorem~\ref{th:D}. Every proper Levi containing the diagonal torus has pure fibre by the product formula for ordinary homology and minimality. Apply \cite[Theorem 1 and Corollary 2]{Ch} over $\C$, with the weight convention dual to homology. In passing to the cohomological convention, finite-stage duality identifies a nonzero weight-graded homology class in the direct limit with a nonzero graded quotient detected in the dual inverse system. Equivalently, compatible functionals are obtained by extending a functional on the limit graded vector space. The equivalence in Chen's theorem therefore excludes purity for this quotient.
\end{proof}

\section{Recovering the weight filtration}\label{sec:test}
There are two issues in using the pair powers to compute homology. The fixed point calculation can miss torsion or give too large an image. Once the equivariant module is known, forgetting the torus requires a derived tensor product. We give separate tests for these steps.

\subsection*{Restriction to subtori}
For a triple $A=\{i,j,k\}$ write $D_A\subset T_0$ for the subtorus $t_i=t_j=t_k$. Take any family $\mathcal A$ of triples such that every five-element set contains a member. Use $n\ge5$ here, since smaller fibres are pure.
\begin{thm}\label{th:R}
For a split regular integral diagonal, the comparison $\rho_\gamma$ in \eqref{eq:def} is an isomorphism if and only if
\begin{equation}\label{eq:triples}
 H_{\rm odd}^{D_A}(X_\gamma)=0\qquad (A\in\mathcal A).
\end{equation}
At size six the two triples $123$ and $456$ suffice. If all proper subdiagonals have pure fibres, any one triple suffices, in any size $n\ge5$.
\end{thm}
\begin{proof}\phantomsection\label{pr:R}
This is a regular sequence criterion in the spirit of the syzygy tests in \cite{AFP,Fr}. Write $u=y_i-y_j$, $v=y_j-y_k$. These characters extend to an integral basis. By \eqref{eq:gysin}, evenness after imposing both equations is equivalent to evenness of $M_\gamma$ and injectivity of $u$ on $M_\gamma$ and of $v$ on $M_\gamma/uM_\gamma$. Indeed if the smaller torus gives even homology, every odd group for the larger torus is the image of one two degrees higher. Boundedness above kills them all, and the same sequence gives injectivity on the even groups. Apply this twice. The converse follows by division.

If $M_\gamma=I_d^\times$, evenness and the first injectivity hold. If $v a=u b$ in the ideal, then $a/u=b/v$ lies in every height-one localization since $u,v$ have no common factor. The intersection computation in Proposition~\ref{p:codim} gives $a/u\in I_d^\times$. This proves the second injectivity.

Conversely, take a prime of least height in the support of a nonzero kernel. In its localization the kernel contains a nonzero element killed by the maximal ideal, since each cyclic submodule has finite length. By Proposition~\ref{p:codim} some block contains at least five indices and hence a tested triple. Its $u$ kills this element, which is impossible. Thus $M_\gamma\subset I_d^\times$. If the cokernel is nonzero, take a prime of least height in its support and a triple in a block as before. Lift a nonzero socle element of the localized cokernel to $a$ in the localized ideal. Then $ua,va$ belong to the localized $M_\gamma$, and $v(ua)=u(va)$. Injectivity modulo $u$ gives $ua\in u(M_\gamma)_\p$, hence $a\in(M_\gamma)_\p$, a contradiction. When all proper subdiagonals are pure, localization at every partition with several blocks is an isomorphism. The only remaining block is the full set.
\end{proof}

\subsection*{Tor and weights}
Let $W_\bullet$ denote the weight filtration on homology. In $\Tor_p^S(M_\gamma,\C)_q$, the subscript $q$ is the internal homological grading. A Koszul generator has internal degree $-2$. We record the Borel--Moore form of the weight argument of Franz and Weber \cite[Theorem 1.6]{FW} with the shifts for these ind-varieties.
\begin{thm}\label{th:W}
If $M_\gamma$ has no $S$-torsion, then
\begin{equation}\label{eq:W}
 \gr^W_{p-i} H_i(X_\gamma)
 \simeq \Tor_p^S(M_\gamma,\C)_{i-p}\qquad (p\ge0)
\end{equation}
as translation modules. These are all the graded pieces, of Tate type. The largest $p$ occurring is $\pd_S M_\gamma$. Under \eqref{eq:triples} one can use $I_d^\times$ on the right with the grading of \eqref{eq:def}.
\end{thm}
\begin{proof}\phantomsection\label{pr:W}
Fixed point localization as in Theorem~\ref{th:D} gives pure, even equivariant homology under the torsion hypothesis. To pass to ordinary homology, use the finite mixed spaces there over $B_N$ of dimension $b$. Take the direct sum of the $n$ character lines, choosing signs so that the Euler classes are $y_i$. Delete all coordinate hyperplanes. The complement is the product of the stage of $X_\gamma$ with $(\C^{N+1}\setminus 0)^n$.

Resolve the complement by the alternating complex of the intersections of the coordinate hyperplanes, starting with the entire bundle in column zero. This is the relative homology complex for the bundle modulo the union, by closed-cover descent. Normalize Borel--Moore homology by the shift $2(b+n)$ and twist $-(b+n)$. In column $p$ there is one rank $n-p$ bundle per $p$-element subset. By Thom isomorphism its row $q$ gives $(M_\gamma)_{q+2p}(-p)$ after passage to the limit. The first differential is the alternating sum of Euler multiplications. The total degree is $p+q$. All maps respect mixed structures. Indeed the finite complexes use proper inclusions, and restriction to a smaller projective base by Gysin maps is transverse to every coordinate subbundle. The stage limit is exact. For fixed total degree there are finitely many columns, each stabilizing by bounded dimension as in Theorem~\ref{th:D}. On the complement only the top Borel--Moore degree of the punctured affine factors contributes in this range for large $N$, by the same dimension bound. The limit therefore computes $H_{p+q}(X_\gamma)$.

The second page is Koszul homology in each row. The weight of row $q$ is $-q$, including the twists. Every higher differential changes the row and hence vanishes. In total degree $i$ the weights $p-i$ increase strictly with the column, so the induced filtration is the weight filtration. This proves \eqref{eq:W}. The minimal resolution in Theorem~\ref{th:D} gives the last nonzero Tor degree.
\end{proof}

\subsection*{A projective dimension bound}
There is also a sufficient condition in any size.

\begin{thm}\label{th:F}
For any split regular integral diagonal, $\pd_S M_\gamma\le2$ implies $\rho_\gamma$ is an isomorphism. For the lists of Theorem~\ref{th:B} this bound is equivalent to the comparison isomorphism, and under that condition
\begin{equation}\label{eq:ordinary}
 H_{2j}(X_\gamma)\simeq (I_w^\times/(y) I_w^\times)_{d-j},\qquad
 H_{2j+1}(X_\gamma)\simeq \Tor^S_1(I_w^\times,\C)_{d-j}
\end{equation}
as translation modules. Subscripts on the right are vertical degrees, including the Koszul shift. For $(6,6,4,4,2,2)$ the conditional odd Betti numbers in each determinant component are
\[
 \begin{array}{c|ccccc}
 i&49&51&53&55&57\\ \hline
 \dim H_i&1&1&2&1&1
 \end{array}
\]
and zero in the other odd degrees.
\end{thm}
\begin{proof}\phantomsection\label{pr:F}
Every prime in the support of $K_\gamma$ or $C_\gamma$ has height at least four by Proposition~\ref{p:codim}. If the kernel is nonzero, localize at a prime of least height $h$ in its support. Its localization has a nonzero socle since every cyclic submodule there has finite length. By self-duality of the Koszul complex on the regular local parameters, this gives nonzero $\Tor_h$ of the localized $M_\gamma$ with the residue field. If the kernel vanishes and the cokernel is nonzero, use a least-height prime in its support. The socle of the cokernel injects into $\operatorname{Ext}^1$ from the residue field to the localized $M_\gamma$, since the localized ideal is torsion-free. This gives nonzero $\Tor_{h-1}$. Both conclusions contradict the bound. Conversely Theorem~\ref{th:B} bounds the ideal projective dimension by one for these lists.

Under the comparison only $p=0,1$ occur in \eqref{eq:W}. For $i=2j$ only $p=0$ can occur and for $i=2j+1$ only $p=1$, by internal parity. In either case the internal degree is $2j$, corresponding to vertical degree $d-j$ as in \eqref{eq:ordinary}. In the example $d=44$. By \eqref{eq:small} and \eqref{eq:two} the horizontal differences kill first Tor, and Laurent inversion replaces its translation ring by $\C[x_1^{\pm1}]$. Its horizontal grading is the determinant component grading, so each generator contributes once in each component.
\end{proof}

\begin{cor}
For a five-entry list as in Theorem~\ref{th:B}, an impure fibre has equivariant projective dimension three or four. For the six-entry example, it is one, three, four or five. If every proper sublist of that example is pure, only one, four and five remain.
\end{cor}
\begin{proof}
The scalar torus gives the upper bound $n-1$. Use Theorem~\ref{th:F} for the first two assertions. For the last one, proper block localizations are isomorphisms in \eqref{eq:def}, so a first nonzero defect has height at least five. The same socle argument applies.
\end{proof}

\section{A finite diagram of projective varieties}\label{sec:box}
The restriction in Theorem~\ref{th:R} can be studied without a purity assumption. Put $\Lambda=\C[x_1^{\pm1},\ldots,x_n^{\pm1}]$ and
\[
 c_i'=\sum_{j\ne i} d_{ij},\qquad
 Z_A=\{L\in X_\gamma : z^{\mathbf c'}\widetilde R\subset L\subset z^{\mathbf 1_A}\widetilde R\},\qquad A\subset\{1,\ldots,n\},
\]
where vector powers act branch by branch. Here $\mathbf 1_A$ is the indicator of $A$. Each $Z_A$ is the disjoint union over dimensions of closed subvarieties of Grassmannians. They parametrize subspaces of
$\bigoplus_i \C[z]/z^{c_i'-\mathbf 1_A(i)}$
stable under $z$ and the diagonal operator $\gamma$. A negative length means the variety is empty.

\begin{thm}\label{th:boxes}
For any subtorus $D'\subset T_0$, including the trivial one, there is a spectral sequence of $\Lambda\otimes H^*(BD')$-modules
\begin{equation}\label{eq:cube}
 E^1_{p,q}=\bigoplus_{|A|=p}\Lambda\otimes H^{D'}_q(Z_A)
 \quad\Longrightarrow\quad H^{D'}_{p+q}(X_\gamma).
\end{equation}
For $i$ in position $s$ of the ordered subset $A$, its face in the first differential is
\[
 (-1)^{s-1}\big[x_i (L\mapsto z^{-\mathbf e_i}L)_*-(L\mapsto L)_*\big]
 \quad\text{to the summand for } A\setminus\{i\}.
\]
The diagram of these proper maps with the indicated translations computes the abutment by totalization at chain level. In particular the abutment is finitely generated over $\Lambda\otimes H^*(BD')$.
\end{thm}
\begin{proof}\phantomsection\label{pr:boxes}
For each lattice $L$ write $z^{l_i}\C[[z]]$ for its projection to branch $i$ and $z^{b_i}\C[[z]]$ for its intersection with that branch. Multiplication by $\prod_{j\ne i}(\gamma-a_j(z))$, now writing $a_j(z)$ for the eigenvalue as in Section~\ref{sec:pass}, acts as a unit times $z^{c_i'}$ on branch $i$ and vanishes elsewhere. Thus $l_i\le b_i\le l_i+c_i'$. The translates $z^u Z_\varnothing$ cover the fibre. Those containing $L$ are indexed precisely by
\[
                 b_i-c_i'\le u_i\le l_i\qquad(1\le i\le n).
\]
For a unit cube with lowest vertex $u$ and directions $A$, the intersection of the varieties at its vertices is $z^u Z_A$.

Restrict first to vertices in $[-N,N]^n$ and to their union of translates. These are cofinal projective stages, since upper and lower lattice bounds give uniform bounds on all projections and intersections. Resolve the constant sheaf of the union by placing the constant sheaves of the closed cube intersections in degrees equal to the dimensions of the cubes, with the cellular coboundary. At $L$ this is the augmented cochain complex of the unit subdivision of a nonempty rectangular box, hence exact. Apply the same resolution on each finite mixed space. Dualizing gives the homological complex with face pushforwards, and the finite filtration by cube dimension gives \eqref{eq:cube} upon stabilization and direct limit. Indeed the closed inclusions of the stages respect the homological complexes, and the cellular resolution is pulled back over the finite torus bases. Factoring out $z^u$ identifies the high face with translation by $x_i$ after division on branch $i$. These are precisely the two displayed maps.

For a finite projective variety the equivariant homology is finitely generated over the coefficient ring by the finite range of the ordinary homology in the base spectral sequence. There are finitely many columns in \eqref{eq:cube}, so Noetherianity proves the assertion.
\end{proof}
If every $Z_A$ has pure homology, the spectral sequence collapses at the second page. Indeed the base spectral sequence as in Theorem~\ref{th:D} gives purity in each equivariant degree, and all later differentials in \eqref{eq:cube} change the weight. This condition would reduce the calculation to the displayed face maps on homology.

For $(6,6,4,4,2,2)$ one has $\mathbf c'=(18,18,16,16,10,10)$. The $64$ terms use spaces of dimensions $88-|A|$. The file \texttt{cube.py} generates the linear maps and their translation factors. Calculating the induced homology and all differentials is still required for the values predicted by Theorem~\ref{th:F}.

\section*{From six points to larger obstructions}
The six-point test needs two drops of size two and a final weight of at least two. It cannot detect $(5,5,3,3,1,1,1)$ or a list with just two distinct values. To deal with the first list we impose both coordinates at the origin and use duality on the whole punctual flag. For the second we keep only the two quotients where the determinant powers change.
The next two computations justify vanishing for full flags through length eight. The first is local on a smooth surface. The second uses ordered points in the plane.
\section{The thresholds}

Let $X$ be a smooth complex surface. Denote by $\dd_n$ the ideal of the reduced union of the pairwise diagonals in $X^n$ and put $c_n=\lct(X^n,\dd_n)$. Let $B^n$ be the isospectral Hilbert scheme and $\partial X^{[n]}$ the reduced divisor of nonreduced subschemes in the Hilbert scheme. Write $d_n$ for the sum of the degrees of the first $n$ monomials in two letters in order of increasing degree, starting with $1$.

\begin{thm}\label{is:iso}
The variety $B^n$ is canonical for $n\le7$, log canonical and noncanonical for $n=8$, and fails to be log canonical for $n\ge9$. The thresholds are
\[
\begin{array}{@{}lrrrrrrr@{}}
\toprule
 n&2&3&4&5&6&7&8\\\midrule
 d_n&1&2&4&6&8&11&14\\
 c_n &2&5/3&3/2&4/3&6/5&12/11&1\\
 \lct(X^{[n]},\partial X^{[n]})&1&5/6&3/4&2/3&3/5&6/11&1/2\\
\bottomrule
\end{array}
\]
For a tuple of any length whose largest collision has size $2\le h\le8$, the local threshold of the big diagonal is $c_h$.
\end{thm}

\begin{thm}\label{is:tri}
If $n=\binom{d+2}{2}$ with $d\ge1$, then
\[
 c_n\le \frac{2(n-1)}{d_n}-\frac{2}{(2d+1)d_n}.
\]
Equality holds at $d=1,2$. The bound on the Hilbert scheme boundary is half the displayed bound.
\end{thm}

Thus Conjecture 2 of Scala \cite{Sc} holds, while Conjectures 1 and 3 fail infinitely often. Scala proved canonicity through five points, log canonicity through seven and failure of log canonicity from nine onwards. His proof introduced the use of reduction modulo primes for these thresholds. We use different products of his type of determinants. The computer calculations below are finite parts of the proof. Sections \ref{is:small} and \ref{is:large} give their recurrences, fields and output.

\subsection{Reduction to the plane}
By Haiman \cite{Hai} and Scala \cite[Proposition 1.5 and \S2.1]{Sc}, $B^n$ is the normal Gorenstein blowup of $\dd_n$, with relative canonical divisor the exceptional divisor $E$ defined by $\dd_n\OO_{B^n}=\OO(-E)$. Consequently $B^n$ is canonical exactly when $c_n>1$ and log canonical exactly when $c_n\ge1$. This follows by comparing discrepancies on a common resolution and using integrality at coefficient one. Song's formula \cite[Proposition 4.3.5]{So}, recalled in \cite[\S2.4]{Sc}, gives the factor $1/2$ for the boundary. Indeed the finite map $B^n\to X^{[n]}$ has ramification divisor $E$ and pulls the boundary back to $2E$, as seen at a simple collision. Hence the pullback of the log canonical divisor with boundary coefficient $u$ is $K_{B^n}+(2u-1)E$. This is also the pullback of $K_{X^n}$ plus $2uE$. The discrepancy formula under finite maps and then the blowup give the assertion.

Analytic coordinates and disjoint neighbourhoods separate the clusters of a tuple. Their ideals form an external product, whose threshold is the minimum by integration. In the plane, every collision specializes to the origin under dilation, so the threshold at the origin is the global one. Translate the last point to the origin, leaving $m=n-1$ pairs $(x_i,y_i)$ of relative coordinates. The remaining two coordinates are free. For a list $M$ of $m$ distinct nonconstant monomials write
\[
             [M]=\det\big(M_j(x_i,y_i)\big)_{1\le i,j\le m}.
\]
These determinants generate the relative ideal by Haiman's alternating ideal theorem \cite{Hai}. Indeed translation is an invertible change over the last point and expansion along its row leaves the determinants above. Conversely each determinant comes from adjoining the constant column before translation. The ordinary order at the origin is $d_n$. Blowing up the origin gives Scala's bound $c_n\le 2m/d_n$. It is strictly below one for $n\ge9$.

\section{A moving tangent line}
For relatively prime integers $0<r<s$ let $D_n(r,s)$ be the sum of the first $n$ weights $ri+sj$ for $(i,j)\in\mathbb N^2$, counted with multiplicity and including zero.
\begin{proposition}\label{is:weight}
For $n\ge3$ one has
\[
            c_n\le\frac{m(r+s)-(s-r)}{D_n(r,s)} .
\]
\end{proposition}
\begin{proof}
Use $\lambda=y_1/x_1$ and $z_i=y_i-\lambda x_i$ for $2\le i\le m$ as birational coordinates together with the $x_i$. Take the monomial valuation of weights $r$ on all $x_i$, $s$ on the $m-1$ variables $z_i$ and zero on $\lambda$. This is divisorial over the generic $\lambda$ by the weighted blowup. The Jacobian contributes $v(x_1)=r$, giving log discrepancy
\[
                  mr+(m-1)s+r=m(r+s)-(s-r).
\]
For each determinant substitute $Y=\lambda X+Z$, with $z_1=0$ on evaluation. Expand by multilinearity. A repeated monomial column gives zero. Each surviving determinant has weight at least $D_n(r,s)$, including the omitted constant column. This proves the bound.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=.86cm,y=.72cm,>=Stealth,font=\small]
\foreach \i in {0,1,2,3,4}{
\foreach \j in {0,1,2,3}{
\pgfmathtruncatemacro{\val}{2*\i+3*\j}
\ifnum\val<7
  \draw[fill=pale,draw=sea] (\i,\j) circle (.283);
  \node[sea] at (\i,\j) {\val};
\else \node[gray] at (\i,\j) {\val};\fi
}}
\draw[rust,thick] (-.4,2.433)--(3.85,-.4);
\node[anchor=north] at (2,-.65) {exponent of $X$};
\node[rotate=90] at (-.83,1.5) {exponent of $Z$};
\node[text width=7.4cm,align=left,anchor=west] at (5,1.35) {Six points use weights $0,2,3,4,5,6$. Either monomial of weight six gives the same bound. The discrepancy is $5\cdot5-1=24$, since the slope of the common tangent line varies. Thus $c_6\le24/20$.};
\end{tikzpicture}
\end{center}
\begin{proof}[Proof of Theorem~\ref{is:tri}, upper bound]
Take $r=d$ and $s=d+1$. The largest weight in total degree $d$ equals the smallest in degree $d+1$. Thus the triangle of degrees at most $d$ realizes the minimum. By symmetry $D_n(d,d+1)=(2d+1)d_n/2$. Apply Proposition~\ref{is:weight}.
\end{proof}

\section{Products of alternants}\label{is:small}
Let $p$ be prime and $\mathfrak m$ the origin ideal in the $2m$ variables. For a polynomial $P$ write $[P]_p$ for the coefficient modulo $p$ of $\prod_{i=1}^m(x_i y_i)^{p-1}$.
\begin{lemma}\label{is:lower}
Suppose $P$ is a product of $k$ integral homogeneous relative alternants of total degree $2m(p-1)$ in all. If $[P]_p\ne0$, then $c_n\ge k/(p-1)$.
\end{lemma}
\begin{proof}
Use the ideal generated by the factors, so reduction of an intersection of ideals is unnecessary. In $P^{1+p+\cdots+p^{e-1}}$ the coefficient at exponents all $p^e-1$ is nonzero modulo $p$. Indeed the first factor must contribute exponents congruent to $p-1$ in each variable. Total degree forces equality, and Frobenius gives the induction. Hence the power $k(p^e-1)/(p-1)$ of the reduced ideal survives modulo $\mathfrak m^{[p^e]}$, the ideal of the $p^e$-th powers of the variables. Take the limit and apply Zhu's comparison $\fpt_0\le\lct_0$ for each prime \cite[Corollary 4.2]{Zhu}. The complex ideal of the factors is contained in the relative diagonal ideal.
\end{proof}

Here and below the letters $X,Y$ stand for column monomials. For $n=3,4,5,6$ use
\[
 A=[D]^a[E]^b,\qquad P=A(x,y)A(y,x).
\]
Order columns within each determinant by increasing exponent of $X$, breaking ties by increasing exponent of $Y$. The signs from simultaneous reordering in both factors cancel.
\[
\begin{array}{cllrrrrr}
\toprule
 n&D&E&a&b&p&k&[P]_p\\\midrule
3& X,Y & X,X^2 &3&2&7&10&1\\
4& X,Y,XY & X,Y,X^2 &2&1&5&6&4\\
5& X,Y,X^2,Y^2 &X,Y,X^2,XY &2&2&7&8&6\\
6& X,Y,X^2,XY,Y^2 & X,Y,X^2,Y^2,X^2Y &4&2&11&12&4\\
\bottomrule
\end{array}
\]
For the last column, use the following recurrence. List the $k$ factors in order, swapping $X,Y$ in the second half without reordering. Write $M_{j,l}$ for the exponent pair in column $l$ of factor $j$. Starting with $C_0(v)=\mathbf 1_{v=0}$, use
\begin{equation}\label{is:rec}
 C_j(v)=\sum_{\sigma\in S_m}\operatorname{sgn}(\sigma)
          C_{j-1}\big((v_i-M_{j,\sigma(i)})_{i=1}^m\big)
                     \pmod p .
\end{equation}
A negative coordinate gives zero. Query $C_k$ at $v_i=(p-1,p-1)$ for every $i$. Formula \eqref{is:rec} is expansion of the last determinant. Sorting the pairs to store a value contributes the sorting sign to power $j$, and a repeated pair at odd $j$ gives zero. The file \texttt{coefficients.cpp} implements this recurrence. A separate computation in \texttt{powers.cpp} forms the first half in increasing order and pairs each exponent list with its swapped complement. These checks give the four displayed residues.

\section{Two sums over cubics}\label{is:large}
If $P$ has total degree $2m(p-1)$ then
\begin{equation}\label{is:sum}
          [P]_p=\sum_{u\in(\F_p^2)^m}P(u) \quad\text{in }\F_p.
\end{equation}
Indeed a positive multiple of $p-1$ in one variable contributes $-1$ on summation and all other exponents, including zero, give zero. The total degree and the even number of variables give the identity.

\subsection{Seven points}
Take $p=23$, $m=6$, $M=(X,Y,X^2,XY,Y^2)$, $F=X^3+Y^3$ and $H=X^3$. Use
\[
                P=[M,F]^{22}[M,H]^2.
\]
For $a\in\F_p^5$ put $C_a=\{u\in\F_p^2:F(u)+a\cdot M(u)=0\}$ and let $v=(M,H)^{\mathsf t}$. Then
\begin{equation}\label{is:gram}
             [P]_{23}=-6!\sum_a\det\left(\sum_{u\in C_a}v(u)v(u)^{\mathsf t}\right)=19\pmod {23}.
\end{equation}
To prove the first equality, the sum of $[M,H]^2$ over all ordered tuples is zero by degree. Fermat's theorem thus leaves the negative of its sum on $[M,F]=0$. Whenever $[M,H]\ne0$, the first five columns are independent. The relation expressing $F$ in their span is then unique, giving precisely one curve $C_a$. On each curve apply Cauchy--Binet to the matrix of the rows $v(u)^{\mathsf t}$. Repeated rows contribute zero and each six-element subset occurs in $6!$ orders.

For the residue in \eqref{is:gram} one can reproduce the sum as follows. For each $A,B,C,D$ in $\F_{23}$ initialize 23 zero matrices $G_e$ of size six. For every $x,y$ compute $z=x^3+y^3+Ax^2+Bxy+Cy^2+Dx$.
\begin{itemize}
\item If $y\ne0$, add $vv^{\mathsf t}$ to $G_{-z/y}$.
\item If $y=0=z$, add it to every $G_e$.
\end{itemize}
Sum the determinants and multiply by $-720$. The file \texttt{cubics.cpp} executes these loops twice. In the shorter loop it normalizes the first nonzero entry of $(A,B,C)$ to one, counting such a triple $22$ times. Simultaneous scaling of the coordinates permutes the linear coefficients and multiplies the Gram determinant by a $22$nd power since the column degrees sum to eleven. Independently, \texttt{moments.py} computes the determinants by Newton identities. The normalized nonzero and zero quadratic parts give sums $4$ and $21$, so $-720(22\cdot4+21)\equiv19$.

\subsection{Eight points}
Take $p=11$, $m=7$, $N=(X,Y,X^2,XY,Y^2,X^2Y,XY^2)$ and $P=[N]^{10}$. For $a\in\PP^6(\F_{11})$ write $b_a$ for the number of affine zeros of $a\cdot N$. Then
\begin{equation}\label{is:moment}
                  [P]_{11}=-\sum_{a\in\PP^6(\F_{11})} b_a^7=1\pmod {11}.
\end{equation}
Indeed a matrix with positive nullity $l$ has $1+p+\cdots+p^{l-1}\equiv1$ projective kernel vectors modulo $p$. Thus the sum counts singular evaluation matrices, with a minus sign. The count of all ordered tuples vanishes in the field. Use \eqref{is:sum} and Fermat's theorem again.

Here is the full loop for the residue. It uses $1+11+\cdots+11^6$ coefficient vectors.
\begin{center}
\begin{minipage}{.89\linewidth}
\small\begin{verbatim}
s = 0
for j in range(7):
    for tail in product(range(11), repeat=6-j):
        a = (0,)*j + (1,) + tail
        b = 0
        for x,y in product(range(11), repeat=2):
            row = (x,y,x*x,x*y,y*y,x*x*y,x*y*y)
            b += (sum(u*v for u,v in zip(a,row)) % 11 == 0)
        s = (s - b**7) % 11
assert s == 1
\end{verbatim}
\end{minipage}
\end{center}
The implementation in \texttt{curves.py} evaluates all suffixes together. A second check in \texttt{hex.cpp} divides each row by $x_i y_i$. The seven exponents become the origin and the six vertices $\pm(1,0),\pm(0,1),\pm(1,-1)$. If $L$ is this Laurent determinant, inversion swaps three column pairs. Thus the constant term of $L^{10}$ equals the negative sum of the squares of the coefficients of $L^5$. The check gives $1$ again.

\begin{proof}[Conclusion of Theorems~\ref{is:iso} and \ref{is:tri}]
The two products in this section have degrees $24\cdot11=12\cdot22$ and $10\cdot14=14\cdot10$. Lemma~\ref{is:lower} gives $12/11$ and $1$, respectively. For the preceding four sizes the same lemma gives $5/3,3/2,4/3,6/5$. Each lower bound equals the upper bound from the origin or Proposition~\ref{is:weight}. The two-point diagonal has codimension two and is smooth. The reductions of \S1 now prove all assertions.
\end{proof}

\section{The Hilbert series of the pair ideals}
Write $R=\C[x_1,y_1,\ldots,x_n,y_n]$, $S=\C[y_1,\ldots,y_n]$ and $P_{ij}=(x_i-x_j,y_i-y_j)$. Give the $x$ variables weight $q$ and the $y$ variables weight $t$. For integers $w_2\ge\cdots\ge w_n\ge0$ put $w_{n+1}=0$ and
\[
       I_w=\bigcap_{i<j}P_{ij}^{w_j},\qquad
       \alpha_j=w_j-w_{j+1}\quad (2\le j\le n).
\]
For a standard Young tableau $T$ put $z_i=q^a t^b$ when the entry $i$ occurs in column $a$ and row $b$, numbered from zero. In each product below omit factors identically equal to $1-1$ before specializing $q,t$.

\begin{thm}\label{fl:hilb}
For $2\le n\le8$ the Hilbert series of $I_w$ is
\begin{equation}\label{fl:formula}
 \frac{1}{(1-q)^n(1-t)^n}
 \sum_T\prod_{j=2}^n\frac{z_j^{w_j}}{1-z_j^{-1}}
 \prod_{i<j}
 \frac{(1-z_i/z_j)(1-qtz_i/z_j)}
 {(1-qz_i/z_j)(1-tz_i/z_j)} .
\end{equation}
Over $S$ the ideal is free for $n\le5$. For $n=6,7,8$ its projective dimension over $S$ is at most $1,3,5$, respectively.
\end{thm}

This gives Conjecture 1.10(a) of Turner \cite{T} in the stated range, reversing the indexing. Turner proved the formula at three points. Haiman's results \cite{Hai} treat equal weights in all sizes. Formula \eqref{fl:formula} concerns the entire ideal. The corresponding generator formula can have negative coefficients at seven points \cite{C}. The bound of one over $S$ at six points is attained by Theorem~\ref{th:B}. Theorems~\ref{ha:ab} and~\ref{ha:eight} sharpen the last two bounds to one and two respectively. Thus a tableau formula for the ideal can hold in the presence of higher Tor.

\subsection{Ordered flags}
Let $\Fl_n$ parametrize quotient algebras
\[
     \C[X,Y]\longrightarrow B_n\longrightarrow B_{n-1}
                 \longrightarrow\cdots\longrightarrow B_1
\]
of the indicated lengths. The support of $\ker(B_j\to B_{j-1})$ gives $(x_j,y_j)$, with $B_0=0$. Write $\pi:\Fl_n\to\Spec R$ for this map. For $J\subseteq\{2,\ldots,n\}$ containing $n$, retain the lengths in $J$ and \emph{all} the ordered support coordinates. Let $W_J$ be the reduced closure of the distinct locus in this product of the ordered base and Hilbert schemes, and $V_J$ its normalization. All maps to the base are projective by Hilbert--Chow. Put $L_j=\det B_j$ and $\LL=\bigotimes_{j\ge2}L_j^{\alpha_j}$.

\begin{thm}\label{fl:flags}
For $n\le8$ the following assertions hold.
\begin{enumerate}
\item $\Fl_n$ is integral, normal and locally a complete intersection. The maps $\Fl_n\to V_J\to B^n$, where $B^n$ is the isospectral Hilbert scheme, are small crepant birational morphisms. All these spaces are Gorenstein, canonical for $n\le7$ and log canonical but noncanonical for $n=8$.
\item For $f:\Fl_n\to V_J$ one has $Rf_*\OO_{\Fl_n}=\OO_{V_J}$. The same holds between any two of the normalizations related by forgetting steps.
\item In ordered evaluation coordinates
\[
              \Gamma(\Fl_n,\LL)= I_w,\qquad H^{i}(\Fl_n,\LL)=0\quad(i>0).
\]
\end{enumerate}
\end{thm}
At eight points, vanishing with zero exponents needs care. There are positive-dimensional fibres on which both $\LL$ and $K_{\Fl_n}$ can be trivial. We contract the omitted steps before applying vanishing. The argument uses the log canonical case of Theorem~\ref{is:iso}.

\section{The dimensions of the fibres}\label{fl:dims}
Let $f_h$ denote the dimension of the full punctual flag scheme at a fixed point of the plane, and let $b_h$ be the largest dimension of the flags over a \emph{fixed} punctual algebra of length $h$. We will use
\begin{equation}\label{fl:bounds}
\begin{array}{lrrrrrrrr}
 \toprule
 h&1&2&3&4&5&6&7&8\\\midrule
 \text{upper bound for } b_h&0&0&1&1&2&4&6&8\\
 \text{upper bound for } f_h&0&1&2&3&4&6&9&12\\
 \bottomrule
\end{array}
\end{equation}
\begin{lemma}\label{fl:socle}
The locus of punctual plane algebras of length $h$ and socle dimension $s$ has dimension at most $h-\binom{s+1}2$.
\end{lemma}
\begin{proof}
Represent the algebra by commuting nilpotents $A,B$ and a cyclic vector. Let $A$ have $r$ Jordan blocks and centralizer dimension $c$. The restriction of its centralizer to $\ker A$ is the full block triangular algebra ordered by block sizes. A homomorphism from $\C[X]/X^u$ to $\C[X]/X^v$ can act nontrivially on the socle exactly for $v\ge u$. The diagonal blocks on the multiplicity spaces give the semisimple quotient of the centralizer. Choosing flags there and requiring strictly triangular diagonal blocks gives the nilpotent locus of dimension at most $c-r$, since a block of size $a$ loses $a$ parameters after its flags are included.

For fixed flags the restriction of $B$ to $\ker A$ ranges over all strictly upper triangular matrices. Read columns in order. At the $j$th failure to enlarge the span, say in column $i$, the preceding span has dimension $i-j$ in the allowed space of dimension $i-1$. Nullity at least $s$ therefore costs at least $\binom s2$ parameters. Add $h^2-c$ for the orbit of $A$ and $h$ for the vector and subtract $h^2$ for the free change of basis. The result is $h-r-\binom s2$, with $r\ge s$.
\end{proof}

\begin{proof}[Proof of \eqref{fl:bounds}]
Deleting one point amounts to dividing by a line in the socle, so the fibre dimension is at most $s-1+b_{h-1}$. A curvilinear algebra has a unique flag. For $h=4$ a noncurvilinear algebra has Hilbert function $(1,2,1)$. Only the line $\mathfrak m^2$ can give a noncurvilinear quotient, and the other choices have dimension at most one. This gives $b_4\le1$. The bound on $s$ in Lemma~\ref{fl:socle} now gives the first row by induction.

Curvilinear algebras vary in dimension $h-1$. The other algebras vary in dimension at most $h-2$ by Brian\c{c}on's irreducibility theorem \cite{B}. For each $s$ on this second locus add $s-1+b_{h-1}$ to the smaller of $h-2$ and $h-\binom{s+1}2$. Taking the maximum with $h-1$ gives the stated upper bounds.
\end{proof}

\subsection{Normality and discrepancies}
An adapted basis presents $\Fl_n$ by two lower triangular matrices $A,B$ and a cyclic vector, modulo invertible lower triangular change of basis. The equations are the $\binom n2$ strictly lower entries of $[A,B]$. To see the local quotient, choose words in $A,B$ applied to the vector whose first $j$ images form a basis on the length $j$ quotient for every $j$. Gaussian elimination on these columns gives a unique upper unitriangular frame under the lower triangular action. Such opens cover by cyclicity. The construction works for families, and also before imposing commutation. The smooth ambient dimension after taking the quotient is $n(n+1)+n-n(n+1)/2$.

Every component therefore has dimension at least $2n$. The data at different support points separate by the primary decomposition, with the order in each cluster prescribed. A cluster of size $h$ costs at least $2h-2-f_h$ in dimension from $2n$. By \eqref{fl:bounds} this is one at a double point and at least two for $3\le h\le8$. The distinct locus is smooth irreducible of dimension $2n$. Hence the equations have the expected codimension, the scheme is locally a complete intersection and generic reducedness implies integrality. Over a single double point the local model is the blowup of its two differences. In one chart its equations are
\[
 (X-x_i)(X-x_j)=0,\qquad Y-y_i=v(X-x_i),\qquad
 y_j-y_i=v(x_j-x_i),
\]
and the other chart exchanges $X,Y$. This proves regularity in codimension one and hence normality.

The full flags now coincide with the ordered graph closure. The projections to the partial closures factor through their normalizations by dominance. They are surjective and the last space $V_{\{n\}}$ is $B^n$ by Haiman. Each projection to $B^n$ is an isomorphism over the distinct and simple double loci. The codimension bounds persist on the intermediate spaces by surjectivity. Thus no map contracts a divisor. The canonical Weil divisors on the normal spaces are pullbacks of the Cartier canonical divisor of $B^n$, by agreement in codimension one. Over the plane this line bundle is $L_n^{-1}$, since the exceptional divisor has ideal $L_n$ \cite{Hai}. The discrepancies on a common resolution agree. The singularity assertions follow from Theorem~\ref{is:iso}, with Gorensteinness of the partial normalizations proved below.

\section{Forgetting steps}
For a reduced complex variety $Y$ write $\DB_Y$ for the zeroth graded piece of its Du Bois complex. We use the projective modification triangle of \cite[Theorem 4.2]{KS}. If $g:Y'\to Y$ is projective and an isomorphism off $Z$, and $Z'$ is the reduced inverse image, then
\[
 \DB_Y\longrightarrow \DB_Z\oplus Rg_*\DB_{Y'}
       \longrightarrow Rg_*\DB_{Z'}\xrightarrow{+1},
\]
where closed immersions are suppressed. Two consequences will be useful. A finite bijection of reduced complex varieties preserves this complex under pushforward. Indeed it is an isomorphism on a dense open of each component, and the triangle reduces the assertion to a smaller closed subset. For a projective bundle $g$ one also has $Rg_*\DB_{Y'}=\DB_Y$, by pulling a smooth hyperresolution back along the bundle and using the structure sheaf calculation term by term.

\begin{lemma}\label{fl:kernels}
Suppose $p:Z\to Y$ is the reduced variety of lines in the kernels of a vector bundle map on a reduced variety $Y$, and every kernel is nonzero. Then the natural map $\DB_Y\to Rp_*\DB_Z$ is an isomorphism.
\end{lemma}
\begin{proof}
On a dense open $U$ of constant rank on each component the assertion is the projective bundle case. Take the closure $Y'$ of the graph of the kernel on $U$ in the relative Grassmannian, using a disjoint union for different ranks. The tautological subbundle on $Y'$ lies in the kernel everywhere. Its projectivization $Z'$ maps to $Z$. Both horizontal modifications in the diagram are isomorphisms over $U$.
\begin{center}
\begin{tikzpicture}[>=Stealth,font=\small]
\foreach \x/\lab in {0/{Z'},4/{Z},8/{Z_{Y\setminus U}}}{
  \node (T\x) at (\x,1.32) {$\lab$};}
\node (L) at (0,0) {$Y'$};
\node (M) at (4,0) {$Y$};
\node (R) at (8,0) {$Y\setminus U$};
\draw[->] (T0)--node[above] {proper} (T4);
\draw[->] (L)--node[below] {proper} (M);
\draw[sea,->] (T0)--node[left] {bundle} (L);
\draw[->] (T4)--node[left] {$p$} (M);
\draw[->] (T8)--node[right,rust] {induction} (R);
\draw[->] (T8)--(T4);
\draw[->] (R)--(M);
\end{tikzpicture}
\end{center}
Compare the two modification triangles after pushforward to $Y$. Over $Y'$ and over the reduced inverse image of $Y\setminus U$ in $Y'$ we have projective bundles. Over $Y\setminus U$ the assertion follows by induction on dimension, taking all inverse images with their reduced structures. These three isomorphisms give the fourth.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fl:flags}(1),(2)]
Forget the unwanted lengths in increasing order. When forgetting $j$, the length $j+1$ is still present. If $i$ is the preceding retained length, put $K=\ker(B_{j+1}\to B_i)$, using $B_0=0$ if necessary. The omitted datum is a line in
\[
              \ker\left(K\xrightarrow{(X-x_{j+1},\,Y-y_{j+1})} K\oplus K\right).
\]
In fact the quotient by this line gives $B_j$. At each support point the residual factors are copies of its residue field and can be ordered as prescribed. Thus every such choice extends to a full flag. Equivalently, refine the kernels of successive quotient maps by composition series at the given points. Since the full flag scheme is integral with dense distinct locus, every extension belongs to the closure. The incidence description is algebraic in both directions by the tautological line and quotient. It therefore gives the reduced variety of kernel lines over $W_J$.

Each of these projections is surjective with connected fibres. So is their composition from $\Fl_n$, by properness. Consequently each normalization $V_J\to W_J$ is bijective, since $\Fl_n$ surjects onto $V_J$ and the normalization is finite. Apply Lemma~\ref{fl:kernels} and invariance under finite bijections. The normalizations are log canonical, hence Du Bois by Koll\'ar and Kov\'acs \cite{KK}. Their $\DB$ complexes are their structure sheaves. We obtain $Rf_*\OO_{\Fl_n}=\OO_{V_J}$. For a further projection between normalizations use composition. Finally, by proper duality the dualizing complex of $V_J$ is
\[
 Rf_*(\omega_{\Fl_n}[2n])\simeq L_n^{-1}[2n],
\]
using the canonical line bundle already computed and the projection formula. In particular $V_J$ is Cohen--Macaulay and Gorenstein.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fl:flags}(3)]
Evaluate a determinant in the ordered coordinates over the distinct locus. A section is a polynomial there and extends to $\Spec R$ since the complement has codimension two. At the simple collision of $i<j$ the frame of $L_k$ evaluates with order one for $k\ge j$ and zero otherwise. This is the determinant of $1,X$ on the two-point chart above. Thus the extension condition is order at least $\sum_{k\ge j}\alpha_k=w_j$ along $P_{ij}$, equivalently membership in $P_{ij}^{w_j}$. These are all divisorial conditions by normality and the dimension bounds.

Retain $n$ and exactly the other lengths with $\alpha_j>0$. On $V_J$ the line $\LL\otimes\omega_{V_J}^{-1}=\LL L_n$ is relatively ample over $\Spec R$. Indeed all its retained powers are positive, the determinants are relatively ample for Hilbert--Chow and normalization is finite. Relative Kodaira vanishing for log canonical varieties \cite[Theorem 1.3]{F} applies. The base is affine, so (2) and the projection formula give the assertion on full flags.
\end{proof}

\section{The character and the homological bound}\label{fl:char}
\begin{proof}[Proof of Theorem~\ref{fl:hilb}]
The torus fixed flags are chains of monomial quotients and correspond to standard tableaux. Their fixed schemes are reduced. In a graded flat deformation, every monomial of the prescribed diagram still generates its weight space and the other weight spaces remain zero by Nakayama. Hence there is no fixed tangent direction.

For clarity we compute the localization factors. Use weights on functions and on the tautological monomials. At a fixed flag, the virtual cotangent character of the commuting equations in the smooth quotient is
\begin{equation}\label{fl:virt}
       \sum_i z_i^{-1} +(q+t-1)\sum_{i\le j} z_i/z_j
                         -qt\sum_{i<j}z_i/z_j .
\end{equation}
The vector gives the first term. The two matrices and gauge directions give the second, and the strictly lower commutator entries give the last. The gauge terms of weight one cancel with the initial $1$ and the off-diagonal contributions of weight one. More explicitly a box other than the first has one or two immediate predecessors to its left or below. It has a southwest neighbour exactly in the second case. Thus it contributes one net unit to offset its diagonal gauge direction. The first box uses the vector.

Here is a justification of the use of \eqref{fl:virt} even when the ambient fixed locus has positive dimension. Apply equivariant coherent $K$-theory localization \cite{Th} in the smooth quotient of cyclic triangular pairs before imposing the commutator, locally at each fixed flag. The equations form a regular section by the dimension calculation. Along the smooth fixed locus the weight-zero equations have independent differentials and their number is its dimension, by the two preceding paragraphs. Their Koszul complex restricts to the class of the reduced point there. The remaining equations contribute their exterior Euler factors, and the moving ambient coordinates give the denominator by self-intersection. This computes the coefficient of the fixed point also on the flag scheme. Indeed equivariant localization identifies classes with support there by the fixed-locus pushforward, or one may perform the calculation on an invariant open excluding all other fixed flags and use localization with support in the commuting locus. The smooth local charts may be chosen by the word bases above, which are torus homogeneous.

It follows that each nontrivial weight $v$ in \eqref{fl:virt} with multiplicity $a_v$ contributes $(1-v)^{-a_v}$. The line contributes $\prod_jz_j^{w_j}$. Push to the ordered affine base by the proper morphism $\pi$. A point at its origin has Hilbert series one, so the resulting sum is precisely \eqref{fl:formula}. Theorem~\ref{fl:flags} identifies this Euler characteristic with the Hilbert series of $I_w$.

For the projective dimension, impose $y_1=\cdots=y_n=0$ on $\Fl_n$. A cluster of size $h$ contributes at most $1+f_h$ dimensions, since the point lies on a line. Using \eqref{fl:bounds} and summing over clusters, the dimension is at most $n+e_n$, with
\[
     e_n=0\ (n\le5),\qquad e_6=1,\quad e_7=3,\quad e_8=5.
\]
Cohen--Macaulayness gives Koszul homology zero in degrees greater than $e_n$ by the grade formula. Tensor with $\LL$ and take derived sections. The terms are acyclic by Theorem~\ref{fl:flags}, and sheaf cohomology can only decrease the homological degree. Hence $\Tor_i^S(I_w,\C)=0$ for $i>e_n$. A graded minimal resolution over $S$ exists by lifting bases successively, since total degrees are bounded below and each graded piece is finite. Its terms tensor to these Tor groups, proving the bounds.
\end{proof}

\section{Two obstructions}
We now sharpen the preliminary dimension bounds. We write $\Fl_n$ for $\FF_n$ and take $\PP$ of a vector space to parametrize its lines. The scheme fibre $X_n$ fixes both coordinates of every ordered point. This is why generic reducedness here is compatible with the double structure obtained earlier by fixing just the vertical coordinates.
Let $w_1\ge\cdots\ge w_n\ge0$ be integers. Set $w_{n+1}=0$, $\alpha_j=w_j-w_{j+1}$, $R=\C[x_i,y_i:1\le i\le n]$, $S=\C[y_1,\ldots,y_n]$ and
\[
              I_w=\bigcap_{i<j}(x_i-x_j,y_i-y_j)^{w_j}.
\]
The first entry is immaterial. For a sublist write its entries in order as $v_i$.

\begin{thm}\label{ha:ab}
For $n\le7$ the projective dimension of $I_w$ over $S$ is one if a sublist satisfies either row of the table and zero otherwise. Projective dimension zero here means that the ideal is free.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Length & Conditions & Smallest list\\\midrule
6 & $v_2-v_3\ge2,\ v_4-v_5\ge2,\ v_6\ge2$& $(6,6,4,4,2,2)$\\
7 & $v_2-v_3\ge2,\ v_4-v_5\ge2,\ v_7\ge1$& $(5,5,3,3,1,1,1)$\\\bottomrule
\end{tabular}
\end{center}
For arbitrary $n$, $r$ disjoint such sublists force $\Tor_r^S(I_w,\C)\ne0$, also after inverting the $x_i$.
\end{thm}
In particular all six-point restrictions of the second example are free. At six the result determines the full range of failure in Turner's Conjecture 1.13(1) \cite{T}. The cycle of Theorem~\ref{cy:algebra} proves nonvanishing in a smaller region, together with a lifting assertion from the product of the alternant ideals. We use Theorem~\ref{fl:flags}, including its vanishing assertion. Our conclusions about the intersection do not require a product formula.

\begin{thm}\label{ha:eight}
For $n=8$ one has $\pd_S I_w\le2$, with equality precisely when
\[
          \alpha_2,\alpha_4,\alpha_8\ge2,\qquad
                         \max(\alpha_6,\min(\alpha_5,\alpha_7))\ge2 .
\]
Eight is the first size with second Tor over $S$.
\end{thm}
For example use $(8,8,6,6,4,4,2,2)$. Theorem~\ref{ha:extra} gives a third minimal obstruction and settles the last weight one at eight. The two possibilities in the maximum come from distinct components of dimension nine. We give formulas for the top Betti spaces over $R$ in Sections~\ref{ha:six}, \ref{ha:seven} and \ref{ha:eightsec}.

\subsection{Homological consequences}
For a positive list take $\gamma=\diag(c_i z^{w_i})$ in $\mathfrak{gl}_n$ with pairwise distinct nonzero $c_i$. Write $\FT_j$ for the positive full twist on the first $j$ strands.
\begin{thm}\label{ha:topo}
If either row of Theorem~\ref{ha:ab} occurs, the affine Springer fibre of $\gamma$ fails equivariant formality, has odd homology and fails the purity conjecture of Goresky, Kottwitz and MacPherson. The closure of $\prod_{j=2}^n\FT_j^{\alpha_j}$ has odd homology in Hochschild degree zero. This includes every strictly decreasing positive list of length at least nine.

The same odd-degree assertion holds for every pure braid with the indicated linking numbers $d_{ij}=v_j$ for $i<j$ on the selected strands, with no condition on the remaining entries. Every link containing a sublink of unknots with these internal linking numbers fails $y$-flatness and has both homological parities.
\end{thm}
The first row gives $\FT_2^2\FT_4^2\FT_6^2$ and the second gives $\FT_2^2\FT_4^2\FT_7$. Both closures are algebraic links, from the branches $Y=c_iX^{w_i}$. These answer Problem 1.33(b) of \cite{K} negatively and contradict the parity prediction in \cite[Conjecture 1.4]{T4}. Freeness by itself gives no converse to Theorem~\ref{ha:topo}.

\section{Top Betti spaces on a punctual fibre}
Use the full flag scheme $\Fl_n$ of plane quotient algebras $B_n\to\cdots\to B_1$ with their ordered support map $\pi:\Fl_n\to\Spec R$. Put
\[
   X_n=\pi^{-1}(0),\qquad f_n=\dim X_n,\qquad L_i=\det B_i,\qquad
   \LL=\prod_{i\ge2} L_i^{\alpha_i},\qquad M=(L_n\LL)^{-1}.
\]
We take the scheme fibre. The inputs from Theorem~\ref{fl:flags} for $n\le8$ are that $\Fl_n$ is Gorenstein of dimension $2n$, $\omega_{\Fl_n}=L_n^{-1}$ and $R\pi_*\LL=I_w$. We suppress constant lines and equivariant weights in all vector space formulas.

\begin{lemma}\label{ha:dual}
For $n\le8$ one has $\pd_R I_w\le f_n$ and
\[
            \Tor_{f_n}^R(I_w,\C)^*\simeq H^{f_n}(X_n,M).
\]
\end{lemma}
\begin{proof}
Proper duality on the equidimensional source and target gives $R\operatorname{Hom}_R(I_w,R)=R\Gamma(\Fl_n,M)$. Derive the tensor product with $\C$ using the coordinate Koszul complex. On the left this gives the dual of the derived fibre of $I_w$ since $R$ is regular. On the right it gives hypercohomology of that Koszul complex on $\Fl_n$ twisted by $M$. Its cohomology sheaves lie in nonpositive degrees, are supported on $X_n$ and have degree-zero term $M|_{X_n}$. Thus only the stated term contributes in degree $f_n$, and higher degrees vanish. Use a minimal graded resolution to read off the bound.
\end{proof}

\begin{lemma}\label{ha:pass}
Given the dimensions
\begin{equation}\label{ha:dim}
\begin{array}{@{}clllllllll@{}}
\toprule
 n &1&2&3&4&5&6&7&8\\\midrule
 f_n &0&1&2&3&4&6&7&9\\
 e_n=f_n-n+1 &0&0&0&0&0&1&1&2\\\bottomrule
\end{array}
\end{equation}
one has $\pd_S I_w\le e_n$. For $n=6,8$ equality holds exactly when $H^{f_n}(X_n,M)\ne0$. This equivalence holds for $n=7$ if all six-entry sublists are free.
\end{lemma}
\begin{proof}
Over the locus where all $y_i=0$, separated clusters of $h$ points contribute $1+f_h$ dimensions each. The maximum total is $n+e_n$. The Koszul grade bound on the Cohen--Macaulay flag scheme and the acyclicity of $\LL$ give the first assertion as in \S\ref{fl:char}. Graded free resolutions over $S$ can be constructed by lifting bases at each step since total degrees are bounded below.

Separate the horizontal translation variable $x_1$. Put $A=\C[x_i-x_1:i>1]$ and use the translation-free ideal $I$ with $I_w=\C[x_1]\otimes I$. Combining the Koszul complexes of $A$ and $S$ gives in top degree
\[
  \Tor^R_{f_n}(I_w,\C)\simeq
       \Tor^A_{n-1}(\Tor^S_{e_n}(I,\C),\C).
\]
No other term can enter or leave this corner. For the cases stated the inner module is supported at the origin of $\Spec A$. Indeed away from total collision invert all cross-cluster horizontal differences. The ideal becomes the product on independent clusters. In sizes six and seven no proper cluster contributes positive Tor under the given hypotheses. At eight the sum of the bounds on any proper decomposition is at most one. The inner module is finite over $A$ by the Koszul presentation, so if nonzero it has a nonzero socle. This proves the claim.
\end{proof}

We use the following elementary consequence of formal functions. For a proper map and a line bundle, $R^i$ vanishes at a point if its fibre has dimension less than $i$, or dimension $i$ with vanishing $H^i$ on the scheme fibre. In the second case the successive quotients on the infinitesimal fibres are quotients of sums of the original fibre sheaf. Their top cohomology still vanishes. The theorem on formal functions and faithful completion give the assertion.

\section{Punctual flags and their dimensions}\label{ha:geometry}
Use inverse systems $D_i=B_i^*$, with divided powers on a two-dimensional space $V$. Thus $D_1=\C$, $\dim D_i=i$ and
\[
       D_i\subset D_{i+1},\qquad \partial_x D_{i+1},\partial_y D_{i+1}\subset D_i .
\]
These strict inclusions for derivatives impose the ordered zero supports over any base. In fact the product of $i$ coordinate functions kills $B_i$, so duality in truncated polynomials describes families as well as points. We have $L_i=(\det D_i)^*$. Write $s_i$ for the socle dimension of $B_i$.

\begin{lemma}\label{ha:extend}
For $i\ge2$ the last extension $X_{i+1}\to X_i$ is the scheme of lines in the kernel of
\[
   Q_i=(D_i\oplus D_i)/\partial(D_i/\C)
       \longrightarrow D_{i-1},\qquad
          (a,b)\longmapsto \partial_y a-\partial_x b.
\]
The ranks are $i+1,i-1$, and $\det Q_i=\det D_i$. The fibre is $\PP^{s_i}$, with $L_{i+1}=L_i\OO(1)$.
\end{lemma}
\begin{proof}
The pair of partials integrates to a polynomial unique modulo constants precisely when the mixed derivatives agree. Gradients from $D_i$ change the lift of the added line. Integration in divided powers works over any complex base. The image has dimension $i-s_i$ by duality with the common kernel of the two multiplications. Taking determinants proves the formula.
\end{proof}

The dimension of the locus of punctual algebras of length $i$ and socle dimension $s$ is at most $i-\binom{s+1}2$ by Lemma~\ref{fl:socle}. Also an ideal with socle dimension $s$ in its quotient has order at least $s$. Indeed the last rank of the minimal resolution is $s$ by the two-variable Koszul complex, and the maximal minors in Hilbert--Burch have size $s$ with entries in the maximal ideal.

\subsection{Lengths through six}
The first five dimensions in \eqref{ha:dim} follow from \S\ref{fl:dims} and the curvilinear locus. We give more detail to identify the top flags. Write $W=\Sym^2 V$. In the following parameter spaces $\PP$ denotes lines. The flags
\begin{equation}\label{ha:base}
 D_2=\C+l,\quad D_3=\C+V,\quad
 D_4=D_3+p,\quad D_5=D_3+U
\end{equation}
form $E_5=\PP(V)\times\Fla(1,2;W)$, where $p\subset U\subset W$ is a line in a plane. Put $N=W/U$ and
\[
           C(U)=\{f\in\Sym^3 V:\partial f\subset U\},
       \qquad H=N\oplus C(U).
\]
The map $\Sym^3V\to N\oplus N$ is onto by dualizing multiplication by a nonzero binary quadratic. Thus $C(U)$ has rank two and $\det H=N^{-1}$. All extensions to length six over $E_5$ form
\begin{equation}\label{ha:e6}
               E_6=\PP(H),\qquad T=D_6/D_5\subset H .
\end{equation}
This is smooth of dimension six.

Here and below Hilbert functions are given in increasing degree. A curvilinear $D_5$ has a unique subflag. Its last extensions form a line of choices in projective space, with a unique noncurvilinear extension obtained by adjoining the missing tangent direction. For type $(1,2,2)$ we have $D_5=\C+V+U$. If $D_3$ is curvilinear, $p$ must be a square in $\PP U$, with finitely many choices because the conic contains no line. The choice of $D_3$ then has dimension one and $D_2$ is prescribed. This gives at most three dimensions including $U$.

Finally, type $(1,2,1,1)$ has the form, in adapted letters $h,z$,
\begin{equation}\label{ha:1211}
       D_5=\C+V+\langle h^2,h^3+a hz+b z^2\rangle .
\end{equation}
Indeed the cubic has derivatives in one quadratic direction. The socle has dimension two precisely for $b=0$. Flags over a fixed such algebra have dimension at most one. The unique noncurvilinear $D_4$ is $\C+V+\langle h^2\rangle$ and has a one-dimensional flag variety. The other choices of $D_4$ are curvilinear with unique subflag. For $b\ne0$ only the noncurvilinear $D_4$ occurs. Thus for type \eqref{ha:1211} the dimensions including the extension are at most $3+1+1$ and $2+1+2$. This proves $f_6=6$ with unique top component $E_6$.

Moreover $X_6$ is generically reduced along $E_6$. Work where $l=\langle h\rangle$ in a moving basis. Write $D_3=\langle 1,h,z+t h^2\rangle$. For $D_4$ the mixed derivative equation of Lemma~\ref{ha:extend} forces $t=0$ when its added quadratic has nonzero $z^2$ coefficient. Indeed the coefficient of $h$ in the mixed derivative equation is $t$ times that unit up to sign. For nonsquare $p$ an extension to $D_5$ then adds just a quadratic since a cubic with both partials in $p$ is zero. These constant rank calculations give the stated bundles on a dense open, scheme-theoretically.

\subsection{Length seven}
Over $s_6=1$ the top dimension is seven, reached over $E_6$. Over $s_6=3$ the order bound forces $D_6=\C+V+W$, and the flags below have dimension at most four, reaching four only over $E_5$. Over $s_6=2$ we need the five-dimensional loci of six-flags. The order bound and the preceding descriptions give the following possibilities.
\begin{enumerate}
\item For type $(1,2,1,1,1)$ the algebra varies in dimension at most three and the flag in dimension at most one. In fact $\mathfrak m^2$ has socle $\mathfrak m^4$ of dimension one, since its successive graded pieces have dimension one and multiplication to each next piece is nonzero. Thus only one socle line gives a noncurvilinear quotient, to which \eqref{ha:1211} applies.
\item For type $(1,2,2,1)$ write $D_6=\C+V+U+\langle f+\delta\rangle$, with $f$ cubic and $\delta$ quadratic modulo $U$. The socle has dimension two precisely for $f=h^3$ up to scale. With $D_5$ of type $(1,2,2)$ this adds one parameter to $D_5$ and its flag, since $h^2\in U$. Equality in dimension five requires \eqref{ha:base}.
\item For the same $D_6$ and $D_5$ of type \eqref{ha:1211} we choose the additional quadratic plane $U$ containing $h^2$, a one-dimensional choice. Equality requires $b\ne0$ generically and $D_4=\C+V+\langle h^2\rangle$. In particular $D_5$ can vary in a projective line between this $D_4$ and $D_6$.
\end{enumerate}
A curvilinear $D_5$ contributes at most four dimensions in the $s_6=2$ case as seen above. This exhausts the Hilbert functions, so $f_7=7$. In summary every top component either lies over $E_5$ or has the last description in item 3. In both cases the flags through $D_4$ vary over a fixed noncurvilinear $D_4$ when $D_2,D_3$ are forgotten.

\subsection{Length eight}
For $s_7=3$ the order bound gives $D_7=\C+V+W+\langle h^3\rangle$, with the cube required by the rank of the derivatives. This locus of seven-flags has dimension at most five. Indeed the direction adds one. Below it either $D_6=\C+V+W$ with four parameters of flags or $D_6$ has type $(1,2,2,1)$ with at most two parameters as a hyperplane. Over the latter fixed $D_6$, the flags through $D_5$ have dimension at most two. The homogeneous $D_5$ is unique with flag dimension two, and the others have at most a line of choices with flag dimension one. Hence these $s_7=3$ flags extend to dimension at most eight.

For $s_7=2$ one needs only the top seven-flags. Over type $(1,2,2,1)$ with cubic a cube the general extension has $s_7=1$. To check this on all the relevant families, the choices of $h$, $U\supset h^2$ and the lower term are irreducible, as are the choices in item 3 for each of the two kinds of $D_3$. The fibre of extensions is a projective plane. Take
\[
        D_6=\C+V+\langle h^2,z^2,h^3\rangle,\qquad
        D_7=D_6+\langle h^4+z^3\rangle .
\]
The derivatives span six dimensions. This $D_6$ permits both \eqref{ha:base} and item 3, taking $h^3+z^2$ in \eqref{ha:1211}. The open rank condition therefore proves the assertion.

The two remaining families give the two top components of $X_8$.
\begin{center}
\begin{tikzpicture}[>=Stealth,font=\small]
\node[draw=sea,fill=pale,inner sep=5pt] (base) at (0,0) {$E_5$};
\node (a) at (3.35,.9) {$T\subset P\subset H$};
\node (b) at (3.35,-.9) {$D_6=\C+V+W$};
\node (c) at (7.15,.9) {$D_7/D_5=P$};
\node (d) at (7.15,-.9) {$D_7/D_6=\langle f\rangle$};
\node[draw=sea,inner sep=5pt] (e) at (10.65,.9) {$D_8\quad (A_8)$};
\node[draw=sea,inner sep=5pt] (f) at (10.65,-.9) {$D_8\quad (B_8')$};
\draw[->] (base)--(a);\draw[->] (base)--(b);
\draw[->] (a)--(c);\draw[->] (b)--(d);
\draw[->] (c)--node[above,rust] {extension}(e);
\draw[->] (d)--node[below,rust] {cubic}(f);
\end{tikzpicture}
\end{center}
For $A_8$, a general $D_6$ over $E_5$ has a cubic with two independent partials. The extensions to $D_7$ are exactly the planes $P\subset H$ containing $T$, since these already give a projective line. Over the smooth base $A_7=\Fla_{E_5}(1,2;H)$ take all extensions to $D_8$. In Lemma~\ref{ha:extend} the target of the map from $Q_7$ can be taken to be $D_5$, since both partials of $D_7$ lie there. We have five equations on a $\PP^7$-bundle over $A_7$. The fibre is a plane except when $P$ contains $N$ and the remaining cubic is a cube. This exception has codimension two on $A_7$ by the finite choice of a square in $U$ and the condition $N\subset P$. The fibre there has dimension three. Thus the equations form a regular sequence with a unique top component, generically smooth. This defines an integral Gorenstein scheme $A_8$ of dimension nine.

For $B_8'$ the added cubic $f$ is unrestricted. For general $f$ every extension to $D_8$ adds another cubic. Their closure is
\[
           B_8'= E_5\times\Fla(1,2;\Sym^3 V).
\]
Both components are generically reduced in $X_8$. For $A_8$ this follows from generic reducedness at six and the successive constant ranks. For $B_8'$ work at a general point of \eqref{ha:base}, near $T=N$, writing $T$ as the graph of a cubic $g\in C(U)$ after trivializing $N$. In the extension to $D_7$ the mixed derivative equation modulo $D_3$ says
\[
                       v_1\partial_y g-v_2\partial_x g=0 ,
\]
where $v_1,v_2$ are the two coefficients of $T$ in a representative of the gradient. At $g=0$ they are the partials of $f$ modulo $U$. For $U=\langle h^2,z^2\rangle$ a general $f$ gives both coefficients nonzero, so this equation is invertible in the two coordinates of $g\in\langle h^3,z^3\rangle$. It forces $g=0$ on the indicated open. The remaining choices are the cubic flags above. In using \eqref{ha:base} here, the open calculation of generic reducedness at six held for every $T$ over that open of $E_5$.
The intersection of $A_8$ and $B_8'$ has dimension at most seven, since $T=N$ has codimension two on $A_7$ and the last cubic choice in $B_8'$ adds two parameters. This finishes \eqref{ha:dim}.

\section{Six points}\label{ha:six}
The restriction from $X_6$ to $E_6$ induces an isomorphism on $H^6(M)$. Indeed the kernel sheaf has support of dimension at most five by generic reducedness and uniqueness of the top component. The determinant lines on $E_6$ are
\[
       L_2=l^*,\quad L_3=\OO,\quad L_4=p^*,\quad
       L_5=N,\quad L_6=NT^* .
\]
The canonical bundles of $E_5,E_6$ are $l^2p^2N^{-2}$ and $l^2p^2N^{-1}T^3$ by the projective bundle formula. Lemma~\ref{ha:dual} and Serre duality give
\begin{equation}\label{ha:betti6}
 \Tor^R_6(I_w,\C)\simeq H^0\left(E_6,
   (l^*)^{\alpha_2-2}(p^*)^{\alpha_4-2}
                  N^{\alpha_5+\alpha_6}(T^*)^{\alpha_6-2}\right).
\end{equation}
The fibres varying $l$, $p$ inside $U$, and $T$ give necessity of the three inequalities. For sufficiency use $NT^*=L_6$ and leave $N^{\alpha_5+2}$. These and the other nonnegative determinant powers are generated by global sections, by the quotient description using truncated polynomials. Lemma~\ref{ha:pass} proves the six-entry assertion. At the smallest example the space in \eqref{ha:betti6} has dimension six, the sections of $\OO(2)$ on the plane parametrizing $U$.

\section{Seven points}\label{ha:seven}
Write $(a,b,c,d,e,f)=(\alpha_2,\ldots,\alpha_7)$. If $f=0$ the final variables are free polynomial variables, so we may assume $f>0$.

\subsection{Last weight one}
The case $f=1$ has a useful simplification. Put $\rho:\PP(Q_6)\to X_6$, with $\OO(-1)$ the added line. In this projective bundle $X_7$ is cut out by the section of $D_5\OO(1)$ of Lemma~\ref{ha:extend}. Use its Koszul complex, twisted by
\[
         \rho^*(L_2^{-a}L_3^{-b}L_4^{-c}L_5^{-d}L_6^{-e-2})
                           \otimes\OO(-2).
\]
The augmentation to $M|_{X_7}$ induces an isomorphism on hypercohomology in degree seven. All negative homology sheaves are supported in dimension at most seven and so contribute only below that degree. On pushing this complex down, the terms $\OO(-2),\ldots,\OO(-6)$ disappear. The last term gives
\[
        R^6\rho_*\OO(-7)\otimes(\det D_5)^*
             =\det Q_6\otimes(\det D_5)^*=L_5 L_6^{-1}
\]
in total degree one. Thus
\[
       H^7(X_7,M)=H^6(X_6,L_2^{-a}L_3^{-b}L_4^{-c}L_5^{1-d} L_6^{-e-3}).
\]
The calculation of \eqref{ha:betti6} gives the top Betti space
\begin{equation}\label{ha:betti7}
        H^0(E_6,(l^*)^{a-2}(p^*)^{c-2}N^{d+e+1}(T^*)^e).
\end{equation}
It is nonzero exactly for $a,c\ge2$. In particular it has dimension three for $(5,5,3,3,1,1,1)$. This argument includes possible nonreduced structure on the other components.

\subsection{Last weight at least two}
We need only rule out a new obstruction when all six-point sublists are free. If $f\ge2$, the six-point tests forbid
\begin{equation}\label{ha:forbid}
       (a\ge2,\ c+d\ge2),\qquad (a+b\ge2,\ d\ge2).
\end{equation}
Indeed omit the fifth or the third entry. Consequently at least one of the following holds.
\[
       a+b\le1,\qquad c+d\le1,\qquad a\le1\ \text{and}\ d\le1.
\]
Forget respectively $(D_2,D_3)$, $(D_4,D_5)$ or $(D_2,D_5)$. Every top component drops in dimension. In the first case $D_4$ is noncurvilinear throughout the generic flags of Section~\ref{ha:geometry}. In the second case one can vary $p$ in $U$ over \eqref{ha:base}, or $D_5$ in item 3. In the third one can vary $l$ over \eqref{ha:base}, or $D_5$ in item 3. In each instance these variations take place in the component through a general point.

For completeness we check the scheme fibres of these omissions. For separated omissions each factor is a point or a projective line, the lines killed by both operators on the intervening two-space. For consecutive omissions take the induced two nilpotents on the intervening three-space and impose strict triangularity in a complete flag. If one linear combination is regular the flag is unique, also in families over the fixed operators by the kernels of its powers. If all combinations have square zero the operators have zero pairwise products by commutation. When both are zero we have the full flag variety. Otherwise the sum of the images lies inside the common kernel. If one has dimension two or the other dimension one, the corresponding plane or line is fixed, leaving a projective line when the other step is free. The remaining case is a single rank-one operator up to scalars. In a basis with only entry $(1,3)$ nonzero, the line is $(l_1,l_2,0)$ and the plane has equation $(0,h_2,h_3)$. Incidence and the remaining strict triangularity condition both reduce to $l_2h_2=0$. This is a reduced union of two projective lines meeting once.

On a positive-dimensional fibre the top cohomology of the restricted $M$ vanishes. For separated steps the degrees are zero or $-1$ on each moving line. For consecutive steps the sum of the two nonnegative powers is at most one. On the union of two lines use normalization and surjectivity of evaluation from the degree-zero component. On the full flag variety project to the step carrying the possible power one, with projective line fibres. This proves the required vanishing in every case.

If the fibre dimension equals $i>0$, formal functions as after Lemma~\ref{ha:pass} now gives vanishing of $R^i$ there. Thus $R^i$ is supported on a set of dimension at most $7-i-1$ for $i>0$ by the fibre dimension theorem. The image itself has dimension at most six. Leray gives $H^7(X_7,M)=0$. Lemma~\ref{ha:pass} completes the free cases. The nonfree cases from sublists follow by separation, as detailed below.

\section{Second Tor at eight points}\label{ha:eightsec}
By generic reducedness the union of the two top components computes $H^9(X_8,M)$, as at six. Their intersection has dimension at most seven, so the restriction sequence for a union makes this top cohomology a direct sum. We now describe the two summands of $\Tor^R_9(I_w,\C)$ by duality.

On $A_8$ put $J=\det P$ and $D=D_8/D_7$. The canonical bundle of $A_7$ is $l^2p^2T^2J^2$ by the relative flag formula. Adjunction in $\PP(Q_7)$ for the five equations with target $D_5$ gives
\[
 \omega_{A_8}=\omega_{A_7} D^3(\det Q_7)^{-1}\det D_5
                       = l^2p^2 T^2 J D^3 .
\]
Here $L_6=NT^*$, $L_7=NJ^*$ and $L_8=NJ^* D^*$. The first summand is the space of sections on $A_8$ of
\[
       (l^*)^{\alpha_2-2}(p^*)^{\alpha_4-2}
        N^{\alpha_5+3+\alpha_6+\alpha_7}
        (T^*)^{\alpha_6-2}(J^*)^{\alpha_7+2}(D^*)^{\alpha_8-2}
                          N^{\alpha_8-2}(J^*)^{\alpha_8-2}.
\]
Varying $l,p,T,D$ in turn gives the four necessary inequalities $\alpha_2,\alpha_4,\alpha_6,\alpha_8\ge2$. They suffice, since collecting $L_6,L_7,L_8$ with the indicated nonnegative powers leaves $N^{\alpha_5+3}$ in addition to the $l,p$ factors.

On $B_8'$ let $F$ and $G$ be the line and plane of cubics, with $J'=\det G$. The canonical bundle is $l^2p^2N^{-2}F^2(J')^3$, and $L_6=\OO$, $L_7=F^*$, $L_8=(J')^*$. Thus the second summand is the space of sections on $B_8'$ of
\begin{equation}\label{ha:second}
        (l^*)^{\alpha_2-2}(p^*)^{\alpha_4-2}
           N^{\alpha_5-2}(F^*)^{\alpha_7-2}
                      ((J')^*)^{\alpha_8-2}.
\end{equation}
Varying the line in the plane of cubics also tests $\alpha_7$. Thus the second summand is nonzero precisely when $\alpha_2,\alpha_4,\alpha_5,\alpha_7,\alpha_8\ge2$. These conditions are sufficient by global generation. Lemma~\ref{ha:pass} gives the assertion for $\pd_S$.

\section{The last weight and a third obstruction}\label{ha:last}
\begin{thm}\label{ha:extra}
At eight points the following statements hold.
\begin{enumerate}
\item If $w_8\le1$, the ideal is free over $S$ exactly when every proper sublist is free.
\item If $\alpha_4,\alpha_5,\alpha_7,\alpha_8\ge2$, then $\pd_S I_w$ is one for $\alpha_2\le1$ and two for $\alpha_2\ge2$. In particular
\[
                      (8,8,8,8,6,4,4,2)\quad\text{and}\quad(9,9,8,8,6,4,4,2)
\]
are nonfree while every proper sublist is free.
\end{enumerate}
Consequently the first length at which every strictly decreasing positive list is nonfree is nine.
\end{thm}
\begin{proof}
The zero case omits the last entry. Suppose $w_8=1$ with no bad proper sublist. By Theorem~\ref{ha:eight} second Tor vanishes. The corner argument of Lemma~\ref{ha:pass} with $e=1$ shows that it suffices to prove $\Tor^R_8(I_w,\C)=0$.

We describe the last extension with its support still free. Over $\Fl_7\times\A^2$, write $(u,v)$ for the last point and let $D_i=B_i^*$ as before. Use the quotient bundle
\[
 Q=\frac{\OO\oplus D_7\oplus D_7}
 {\{(\lambda(1),(X-u)\lambda,(Y-v)\lambda):\lambda\in D_7\}}.
\]
The map in the denominator is a subbundle inclusion since $1$ is cyclic. The rank is eight and $\det Q=\det D_7$. The scheme $\Fl_8$ is the zero scheme on $\PP(Q)$ of the seven equations from
\[
      (c,a,b)\longmapsto (Y-v)a-(X-u)b\in D_7 .
\]
Indeed a lift of the new generator in the dual has value $c$ on $1$ and images $a,b$ under $X-u,Y-v$. Conversely these formulas define the commuting actions on the extension and the evaluation at $1$. Dualizing, the distinguished vector is cyclic. Failure of cyclicity would give a lift with zero value and both images zero, excluded by the projective quotient. This argument works in families by changing a local generator of the line. The equations are regular by the dimensions of the two flag schemes and the Cohen--Macaulay property of the ambient bundle.

The negative line for duality is the pullback of
$M'=L_7^{-2}\prod_{j=2}^7 L_j^{-\alpha_j}$ times $\OO(-2)$. As in Section~\ref{ha:seven}, push down the Koszul resolution. The last two terms survive, giving
\[
                    M'\otimes [Q\longrightarrow D_7]
\]
in degrees zero and one. Indeed $R^7\OO(-9)=Q\det Q$ and $R^7\OO(-8)=\det Q$, and the differential is the displayed map by duality on the bundle. All statements are relative to the seven-flag and the last two coordinates.

Now take the derived fibre over the ordered origin. Since $f_7=7$, its degree eight comes only from $H^7$ of the ordinary cokernel on $X_7$. This follows from the same support argument as Lemma~\ref{ha:dual}. It is a quotient of $H^7(X_7,M'\otimes D_7)$ by right exactness in top degree. This last group vanishes by the omissions in Section~\ref{ha:seven}. Indeed the forbidden pairs \eqref{ha:forbid} now follow by deleting the fifth or third position to give the seven-point test. The extra vector bundle and the changed power at seven descend under every omission used there. This proves part 1.

For part 2, Theorem~\ref{ha:eight} settles $\alpha_2\ge2$. Put $a=\alpha_2\le1$ and forget $D_2$ on the full flag scheme, retaining all ordered supports, and take the scheme-theoretic image $Y$. The fibres are points or projective lines. Write $M=L_2^{-a}M_0$ with $M_0$ descending. Since $L_2^{-a}$ has degree $-a$ on every projective line fibre, formal functions gives vanishing of its higher direct images. Let $g:\Fl_8\to Y$ be the projection. The origin fibre $Y_0$ has dimension at most eight, since both nine-dimensional components lose one parameter. Outside the locus where the length-three algebra is noncurvilinear the projection on the punctual fibre is one-to-one. On that locus the same conclusion on dimension follows from the projective line fibres. By duality and the Koszul argument of Lemma~\ref{ha:dual} on $Y$, we have
\[
     \Tor_8^R(I_w,\C)^*=H^8(Y_0,(g_*L_2^{-a})|_{Y_0}\otimes M_0).
\]
The closed reduced image $Z'$ of $B_8'$ there is the product
$\Fla(1,2;W)\times\Fla(1,2;\Sym^3 V)$. We construct a surjection
\[
                (g_*L_2^{-a})|_{Z'}\longrightarrow \OO_{Z'} .
\]
For $a=0$ use restriction, since the removed projective line is a product factor on $B_8'$.

For $a=1$ every local section upstairs restricts to zero on this line. We use its first derivative. Fix $0\ne h\in V$ and put $D_2=\langle1,h\rangle$ over $Z'$. Over the dual numbers deform every $D_i$ by the linear embedding
\[
          f\longmapsto f+\epsilon h(f-f(0)),\qquad \epsilon^2=0 .
\]
Here we use ordinary polynomial multiplication and differentiation in the inverse system. Conjugating either derivative $\partial_j$ by this embedding gives
\[
    \partial_j f+\epsilon\big((\partial_j h)(f-f(0))+h(\partial_j f)(0)\big).
\]
This preserves the entire flag. At the first step the correction vanishes, at the second it acts by $2\partial_j h$ on the new line and thereafter by $\partial_j h$ on each successive quotient. Evaluation at zero remains cyclic on the dual by Nakayama. We obtain a family in $\Fl_8$ with moving ordered supports.

Pull back a section of $g_*L_2^{-1}$ along this family and take its coefficient of $\epsilon$ in $D_2/D_1=\C h$, using $L_2^{-1}=D_2/D_1$ via the constant at the first point. This is well defined without a choice of lift of the frame and is linear over functions on $Z'$ since the constant coefficient always vanishes. The difference of the evaluations at the second and first ordered points is a section of $L_2^{-1}$. Its derivative is $2h$ by the calculated support velocities. This proves the surjection.

Right exactness in top degree now gives a quotient $H^8(Z',M_0)$ of the displayed dual Tor. Its dual is given by \eqref{ha:second} with the $l$ factor omitted, and is nonzero. The Koszul spectral sequence with seven independent horizontal differences forces positive vertical Tor, and Theorem~\ref{ha:eight} bounds its degree by one. For the displayed examples the only drops of size two before the last position are at $4,5,7$, and any drop of size at least two across a longer interval uses one of them. Two drops separated by at least two indices and leaving two further entries after the later drop are impossible. This proves the claim about proper sublists.

Finally $(8,7,6,5,4,3,2,1)$ passes both shorter tests. In each, the two drops of size at least two need at least two skipped positions, and the six-entry test also requires a final entry at least two. All shorter strictly decreasing consecutive lists ending at one occur as sublists. Length nine and above were covered by Theorem~\ref{ha:topo}.
\end{proof}

The argument of Theorem~\ref{ha:topo} applies also to every eight-point list in Theorem~\ref{ha:extra}(2) and to its occurrence as a sublist. In particular $\FT_4^2\FT_5^2\FT_7^2\FT_8^2$ has odd homological degree in Hochschild degree zero.

\section{Separation and homology}
\begin{proof}[Completion of Theorem~\ref{ha:ab}]
For each bad block by itself, first Tor is nonzero. Translation makes it nonzero locally at every common horizontal value. Give distinct nonzero values to the blocks and the other singletons. Inverting all cross-block horizontal differences removes all corresponding conditions. The remaining tensor product has nonzero $r$th Tor by the K\"unneth formula, using degree one in each block. This proves the assertion both before and after inversion of the $x_i$. It permits arbitrary nonnegative pair orders between the blocks.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ha:topo}]
The splitting argument of Theorem~\ref{th:D} and Corollary~\ref{c:braid} uses only the internal orders on a block and nonfreeness of its pair intersection after inverting horizontal coordinates. Apply Theorem~\ref{ha:ab} on the selected six or seven strands. For a strictly decreasing positive list of length nine take positions $1,2,4,5,7,8$. The same argument works for the eight-strand obstruction of Theorem~\ref{ha:extra}(2).

For arbitrary links, Theorem~\ref{un:main} below would identify the Hochschild-degree-zero summand of a free block with the pair intersection, a contradiction. Separate the other components by inverting the cross differences. The split factors have a free common translation parameter on each block, so this localization cannot remove the first Tor at the internal origin. More explicitly, use the differences within each block as variables and extend by one common variable per block. Tensor the first Tor on the obstructed block with degree-zero specializations on the other factors and with the ring of common variables localized away from their differences. The knot factors are nonzero by their HOMFLY-PT polynomials. Thus the original module cannot be free. Parity would imply freeness by \cite[Theorem 1.17]{GH}.
\end{proof}
The argument for Levi subgroups in \S\ref{sec:pass} applies to the seven-entry row with type $A_6$ as well. Each disjoint obstructed block contributes at least one to the projective dimension bound. The calculation of second Tor in Theorem~\ref{ha:eight} concerns the ideal itself. Identifying the equivariant module with a rescaled intersection requires a separate comparison.
\section{The linking numbers}
Let $L$ be an oriented link in $S^3$ with $r$ unknotted components. Write $d_{ij}$ for their linking numbers and use the unreduced triply graded homology $\HHH$ over $\C$. Parity means that all its homological degrees have the same parity. Let $M=\HY(L)$ denote the $y$-ified homology of Gorsky and Hogancamp \cite{GH}. Use
\[
 P=\C[\mathbf x],\quad S=\C[\mathbf y],\quad R=P\otimes S,\quad
 \super=R\otimes\bigwedge(\theta_1,\ldots,\theta_r),\quad
 \mathfrak p_{ij}=(x_i-x_j,y_i-y_j,\theta_i-\theta_j).
\]
All variables are indexed by components. Put $q=Q^2$, $t=T^2Q^{-2}$ and $z=AQ^{-2}$, the three weights of $x,y,\theta$ in the notation of \cite{GH}. Use the unlink grading after splitting, as specified below.

\begin{thm}\label{un:main}
If $M$ is torsion-free over $S$, then all $d_{ij}\ge0$. If $M$ is free over $S$, equivalently if $L$ has parity, then
\begin{equation}\label{un:intersection}
      M\simeq J(d):=\bigcap_{i<j}\mathfrak p_{ij}^{d_{ij}},
                 \qquad \HHH(L)\simeq J(d)/(\mathbf y)J(d)
\end{equation}
as graded modules in the splitting convention of Section~\ref{un:split}. For $r=2$ torsion-freeness already implies both formulas.
\end{thm}

Thus an obstruction to freeness in any exterior degree of this intersection obstructs parity for every link of unknots with the given linking numbers. Already the ordinary pair-power intersection in degree zero gives such obstructions by Theorem~\ref{ha:ab}. For two components the answer is exactly the module of the closure of $\sigma_1^{2d_{12}}$ \cite[Proposition 5.3]{GH}.
\section{The image of the splitting map}\label{un:split}
We recall the conventions in some detail. Choose a braid diagram, and split the components by changing crossings between them. Normalize the homology of the resulting braid as that of the unlink and apply the same shift to the original braid. This convention agrees with the braid grading for pure braids. In general the shift only involves the strand number, the number of components and the exponent sum after splitting, which is the original sum minus $2\ell$ for $\ell=\sum_{i<j}d_{ij}$.

The splitting map \cite[Theorem 1.14 and Proposition 4.12]{GH} is $\super$-linear of degree a power of $t$ and becomes an isomorphism after inverting the parameter differences. Thus torsion-freeness gives an embedding into $\super$. Remove all common factors $y_i-y_j$ from the image. We obtain
\[
                   M\simeq t^b J,\qquad J\subseteq\super ,
\]
where $J$ is a graded ideal with no common parameter divisor. Two identifications over $\operatorname{Frac}(S)$ differ by a scalar there, since the units in Hochschild degree zero of the generic algebra are scalars. In particular the image after removing common factors is unique. It is invariant under common translations of each set of coordinates. This follows from the difference formulas in the crossings and the Hochschild resolution. Translating the embedding gives another normalized image.

The implication from parity to freeness is \cite[Theorem 1.17]{GH}. Conversely, if $M$ is free then specialization at zero computes $\HHH(L)$ as a graded module, by the long exact sequence for one parameter at a time. The embedding gives even degrees in the chosen normalization. For two components $M$ is extended from $\C[y_1-y_2]$ since the crossing formulas use only differences. In that case torsion-free implies free by decomposing into finite graded pieces at fixed Hochschild degree and fixed sum of $Q$ and $T$ degrees.

\begin{lemma}\label{un:normal}
Suppose $M$ is $S$-free. In the preceding embedding $b=0$, and the coefficient ideals $J_0,J_r$ in exterior degrees zero and $r$ have no common polynomial factor in their respective sets of generators.
\end{lemma}
\begin{proof}
Both ideals contain products of powers of parameter differences. The top ideal has no common factor, since any coefficient of any element of $J$ can be put at the top by multiplying by the complementary exterior product. Write the greatest common divisor at the bottom as a polynomial of $t$-degree $s$.

Let $F(q,z)$ be $(1-q)^r$ times the Euler series of $\HHH(L)$ at $T=-1$ in our grading. It is a polynomial of degree at most $r$ in $z$. Specialization from $M$ gives
\[
    [z^0] F=q^{-b-s}+O((q-1)^2),\qquad
    [z^r] F=q^{-b}+O((q-1)^2).
\]
Indeed after dividing out the common factor, the quotient of $R$ by either ideal has codimension at least two or vanishes. Its Hilbert numerator belongs to $(1-q,1-t)^2$. For example specialize $q,t$ to arbitrary positive integral powers of one variable and apply the dimension bound, then use two independent choices of powers. Set $t=q^{-1}$ at the end.

Compare with any pure braid $\gamma$ with the given linking numbers, obtained by multiplying twists on individual pairs with signs. Write $F_\gamma$ in the same convention. For $Q=e^h$ and any $N\ge1$, the normalization in \cite[\S1.6]{GH} gives
\[
 \frac{F(q,-q^N)}{(1-q^N)^r}
           = Q^{-2N\ell}\frac{P_L(Q,Q^N)}{P_{U_r}(Q,Q^N)} ,
\]
where $P_L$ is the multiplicative HOMFLY-PT polynomial. Indeed changing the exponent sum by $2\ell$ changes the normalizing factor by $Q^{-2\ell}A^\ell T^{-\ell}$, which becomes $Q^{2N\ell}$. The two polynomial ratios agree modulo $h^2$: splitting by a crossing change contributes in degree one only a constant times its sign by the skein relation, and the signed totals agree. The components on both sides are unknots. Consequently $F-F_\gamma$ at $z=-q^N$ is $O(h^{r+2})$. Interpolating at $N=1,\ldots,r+1$ loses at most $r$ orders, since the pairwise node differences have simple zeros. All coefficients thus agree modulo $h^2$.

For a pure braid the two extreme coefficients are the normalized Euler traces on the bimodule centre and the quotient by commutators, with the top exterior weight removed. Each is $1+O(h^2)$. Indeed a crossing change gives $Q-Q^{-1}$ times the trace with the crossing deleted, up to sign. At $Q=1$ the latter trace is zero. Multiplying a Hilbert series by $(1-q)^r$ and evaluating at one takes generic rank. Over the rational function field the simple bimodule splits into the identity and the transposition graphs. Thus a Rouquier generator specializes in the Grothendieck group to its transposition graph, and the centre or commutator quotient retains only identity graphs. The deleted braid has nonidentity permutation. Changing crossings to trivialize the original braid proves the assertion. Hence $b=s=0$.
\end{proof}

\section{Two unknots}
Assume $r=2$ and $M$ is torsion-free over $S$. Write $u=x_1-x_2$, $v=y_1-y_2$, $\eta=\theta_1-\theta_2$, $\lambda=\theta_2$ and $\mathfrak m=(u,v)$.

\begin{lemma}\label{un:powers}
Each of $J_0,J_2$ is a power of $\mathfrak m$.
\end{lemma}
\begin{proof}
Gorsky, Hogancamp and Mellit \cite[Theorem 1.11 and Corollary 1.12]{GHM} give an $\mathfrak{sl}_2$ action in each Hochschild degree intertwining multiplication by the component coordinates, which occur in standard pairs. In particular a Lie operator $D$ on either coefficient ideal $I$ of Lemma~\ref{un:normal} satisfies $D(af)=\delta(a)f+aD(f)$, where $\delta$ is the corresponding linear derivation on $R$. Thus $D-\delta:I\to R$ is multiplication by a rational function, by passing to the fraction field. The function is polynomial since $I$ has no common divisor. Hence $I$ is stable under $\delta$. This reasoning requires no compatibility between the splitting map and the Lie action.

Translation invariance gives extension from $\C[u,v]$ by interpolation in the translation coordinates. Every homogeneous piece of $\C[u,v]$ is irreducible under $\mathfrak{sl}_2$. Since the ideals are homogeneous and nonzero, the first nonzero piece determines the power.
\end{proof}

\begin{lemma}\label{un:contract}
If $J_0=\mathfrak m^a$ and $J_2=\mathfrak m^c$, then $c\le a\le c+1$ and
\[
          J^1=\lambda J_0\oplus\eta J_2 .
\]
\end{lemma}
\begin{proof}
The ideal admits the contractions $\iota_1,\iota_x$ with values $1,x_i$ respectively on $\theta_i$. Here are the details. In the Koszul cochain model for Hochschild cohomology of a Soergel bimodule the differential is exterior multiplication by $\sum_j(X_j-X_j')\theta_j$ on the strand variables. Contract by the vectors with entries $1$ or $(X_j+X_j')/2$. The anticommutators vanish, since the left and right actions of the first and second power sums agree. These operators are natural in bimodule maps and therefore act after taking the Hochschild cohomology of each term and the $y$-ified differential. The exterior action is the Koszul action by \cite[\S3.4]{GH}. On a chosen strand of component $i$ the anticommutators with exterior multiplication are $1$ and $x_i$, since the two strand actions agree in Hochschild cohomology. After inverting parameter differences these identities determine the contractions on the unlink algebra, as they vanish on exterior degree zero. Restriction proves the assertion on $J$.

Multiplication gives $J_0\subseteq J_2$. Contracting $\lambda\eta J_2$ by $\iota_1$ puts $\eta J_2$ in $J^1$. Conversely contraction of $\lambda f+\eta g$ by $\iota_1$ puts $f$ in $J_0$, and multiplication by $\lambda$ puts $g$ in $J_2$. Finally $\iota_x(\eta J_2)=u J_2\subseteq J_0$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{un:main} for two components]
If $a=c+1$, the ideal is $(u,v,\eta)^a$ by Lemma~\ref{un:contract}. This is the graded two-strand module for $a$ full twists by \cite[Proposition 5.3]{GH}. Its Euler series satisfies the ratio in Lemma~\ref{un:normal} with $\ell=a$. Set $N=1$, for which the multiplicative polynomial has value one on every link. We obtain $q^{-d_{12}}=q^{-a}$.

If $a=c$, we have $J=\mathfrak m^a\super$. Write $B_a(q)=\sum_{i,j\ge0,\ i+j<a}q^{i-j}$. The same specialization gives
\[
               q^{-d_{12}}=1-(1-q)(1-q^{-1})B_a(q).
\]
The derivative at one gives $d_{12}=0$, then $a=0$. Thus $J$ is the full algebra and \eqref{un:intersection} holds also for zero linking number.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{un:main}]
Torsion-freeness over $S$ passes to pairs. Otherwise a torsion element in the pair module survives after separating all other components by inverting cross differences. Indeed the pair module is freely extended in the common parameter, and the other components contribute free unknot factors. This proves nonnegativity. The same argument applies to any sublink.

When $M$ is free, compare the embedding of Section~\ref{un:split} with the splitting leaving just one pair together over the parameter prime $(y_i-y_j)$. The two-component result gives the localized ideal $\mathfrak p_{ij}^{d_{ij}}$. The generic identifications differ by a scalar, which must be a unit at this prime since neither image has a common parameter factor there. At other height-one primes the image is the full algebra. A free module is the intersection of its height-one localizations by taking basis coordinates. Each pair ideal power contracts from the indicated prime, as is seen by using $\theta_i-\theta_j$ as one of the exterior variables. The coefficient conditions are ordinary powers of $(x_i-x_j,y_i-y_j)$ of orders $d_{ij}$ or $(d_{ij}-1)_+$. This proves \eqref{un:intersection}, with the grading fixed by Lemma~\ref{un:normal}.
\end{proof}
\section{A first Tor class from a product of alternants}
Take six positive valuations in decreasing order, denoted by $v_i=w_i$ when the block is the whole list. Put $w_{n+1}=0$ and $\alpha_j=w_j-w_{j+1}$. For the lift from the product we use the stronger inequalities
\begin{equation}\label{cy:condition}
        (v_2-v_3,v_3-v_4,v_4-v_5,v_5-v_6,v_6)\ \ge\ (6,3,6,2,3).
\end{equation}
Put $R=\C[x_1,y_1,\ldots,x_n,y_n]$, $S=\C[y_1,\ldots,y_n]$ and
\[
 I_w=\bigcap_{i<j}(x_i-x_j,y_i-y_j)^{w_j},
 \qquad I_w^\times=I_w R[(x_1\cdots x_n)^{-1}].
\]
Let $J_j$ be the ideal of alternants in the first $j$ pairs and $M_w=\prod_{j=2}^nJ_j^{\alpha_j}$. The inclusion $M_w\subseteq I_w$ follows from vanishing along each pair diagonal.

\begin{thm}\label{cy:algebra}
For $n=6$ and \eqref{cy:condition}, the map
\[
    \Tor^S_1(M_w,\C)\longrightarrow\Tor^S_1(I_w,\C)
\]
is nonzero, even locally at $x_1=\cdots=x_6=b$ for every $b\in\C$. The projective dimensions of $I_w$ and $I_w^\times$ over $S$ are one. If $r$ disjoint six-element subsets satisfy \eqref{cy:condition}, both ideals $I_w$ and $I_w^\times$ have nonzero $\Tor^S_r(-,\C)$.
\end{thm}

The proof of nonvanishing below only uses the geometry of flags of length six in codimension one. The upper bound on projective dimension and freeness over $S$ for every weight list of length at most five are proved in Theorems~\ref{fl:hilb} and~\ref{ha:ab}. In particular six is sharp for failure of universal freeness in \cite[Conjecture 1.13(1)]{T}. This minimality statement concerns the ideals. The implications to homology that we use go in one direction.

\section{A relation on six ordered points}
Use plane letters $X,Y$. On the ordered full flag Hilbert scheme $\Fl_6$ write $B_j$ for the quotient of length $j$. Work on the chart where the first $j$ entries of
\begin{equation}\label{cy:words}
                  1,\quad Y,\quad X,\quad Y^2,\quad XY,\quad Y^3
\end{equation}
form a basis of $B_j$ for every $j$. Write $\Delta_j$ for the corresponding evaluation determinant on distinct ordered points. For any monomial $m$ let $[m]_j$ denote its last coefficient in that basis on $B_j$. Cramer's rule writes it as an alternant divided by $\Delta_j$. The chart is defined by the basis condition, so these functions remain regular at collisions.

We use the following consequence of \S\ref{fl:dims}. If $F\in I_w$, then on the chart
\begin{equation}\label{cy:regular}
            \frac{F}{\prod_{j=2}^6\Delta_j^{\alpha_j}}
                 \quad\text{extends regularly}.
\end{equation}
Indeed $\Fl_6$ is integral and normal. Its only divisors over collisions have one double point $i<j$ generically. The local model is the blowup of the two coordinate differences. Each $\Delta_k$ in the chosen frame has order one if $k\ge j$ and zero otherwise, so the denominator has order $w_j$. This proves \eqref{cy:regular} by the pair condition. This use of the flag scheme needs neither cohomology vanishing nor an equality of product and intersection ideals.

\subsection{The coordinates}
Set $p_i=x_{i+1}-x_i$ and $u_i=y_{i+1}-y_i$. Use the ten functions
\[
\begin{array}{c|llll}
j&\multicolumn{4}{l}{\text{last coefficients}}\\\hline
2&a=[X]_2\\
3&t=[Y^2]_3& k=[XY]_3\\
4&c=[XY]_4&d=[X^2]_4\\
5&e=[X^2]_5&s=[Y^3]_5\\
6&f=[XY^2]_6&z=[X^2Y]_6&w=[X^2]_6 .
\end{array}
\]
Within this calculation $w$ is a scalar coordinate. Put
\begin{align*}
 l&=c-a, & b&=d-ac, & h&=f-c, & E&=e-2a,\\
 S_0&=s-t,& g&=z-cf+(ct-k)w,&
 A&=at+u_1+u_2,& U&=u_1+2u_2+u_3+u_4,\\
 D&=cS_0-Et+U,& P&=b-la,& Q&=b-lc,& W&=hc-g.
\end{align*}
To see the origin of the relation, make the basis triangular. From the $j$th monomial subtract its expansion on $B_{j-1}$. The resulting vectors project to zero on the preceding quotient. The multiplication matrices for $X,Y$ are lower triangular, with diagonals $x_i,y_i$. Denote their entries by $A_{ji},B_{ji}$. The entries we need are
\begin{equation}\label{cy:entries}
\begin{array}{c|rrrrrr}
 ji &21&31&32&42&43&52\\\hline
 A_{ji}&a&1&A&c&b&1\\
 B_{ji}&1&0&t&1&l&0\\[2pt]
\hline
 ji&53&54&64&65\\\hline
 A_{ji}& e-a&D&f-tw&g\\
 B_{ji}& 1&S_0&1&h .
\end{array}
\end{equation}
For example the fifth vector is $XY-cY^2+(ct-k)X$ modulo $1,Y$, giving the column labelled $65$. For the two entries $A,D$ use the commutator in positions $31,52$. Its general equation is
\begin{equation}\label{cy:comm}
 (x_j-x_i)B_{ji}-(y_j-y_i)A_{ji}
        +\sum_{i<m<j}(A_{jm}B_{mi}-B_{jm}A_{mi})=0 .
\end{equation}
The remaining displayed entries follow by taking the indicated last coefficients in the triangular basis.

\subsection{Eliminating the horizontal differences}
Put
\begin{align*}
 r_1&=-bh u_3+lh\{l(u_1+u_2)+c(u_2+u_3)\},\\
 r_2&=-bh u_3+lh\{-lU+(e-a)(u_3+u_4)\},\\
 r_3&=-gl u_5+lh\{hU+(f-tw)(u_4+u_5)\}.
\end{align*}
Use $43,65$ in \eqref{cy:comm} to remove $p_3,p_5$ from $42,53,64$, respectively. The resulting equations are
\begin{equation}\label{cy:three}
 \begin{aligned}
  lh(p_2+Pt)&=r_1,\\
  lh(p_4-QS_0-lEt)&=r_2,\\
  lh(p_4-WS_0+hEt)&=r_3.
 \end{aligned}
\end{equation}
Set $H=Q-W$, $J=(l+h)E$, $K=lW+Qh$, and
\[
                R_1=r_1t-lhAu_2,\qquad
                R_2=r_2S_0-lhDu_4.
\]
The last two equations of \eqref{cy:three} give a linear relation in $S_0,t$. The commutators $32,54$ give two quadratic relations.
\begin{center}
\begin{tikzpicture}[font=\small,>=Stealth]
\node[draw=sea,fill=pale,rounded corners=1pt,inner sep=7pt] (a) at (0,1) {$lh(HS_0+Jt)=r_3-r_2$};
\node[draw=sea,fill=pale,rounded corners=1pt,inner sep=7pt] (b) at (-3.8,-.35) {$lhPt^2=R_1$};
\node[draw=sea,fill=pale,rounded corners=1pt,inner sep=7pt] (c) at (3.45,-.35) {$lh(QS_0^2+lES_0t)=-R_2$};
\node[rust] (d) at (-.5,-1.65) {$EKJ R_1+P\{H^2R_2+(HQS_0-EKt)(r_3-r_2)\}=0$};
\draw[->,sea] (a)--(d);
\draw[->,sea] (b)--(d);
\draw[->,sea] (c)--(d);
\end{tikzpicture}
\end{center}
Indeed $QJ-EK=lEH$. Multiply the linear relation by $P(HQS_0-EKt)$ and substitute both quadratic relations. Denote the left side of the bottom equality by $\mathcal R$.

\section{A Koszul class detected over the dual numbers}
Treat the ten last coefficients and the five $u_i$ as independent indeterminates. Every monomial of $\mathcal R$ contains some $u_i$. Write $\mathcal R=\sum_i u_i F_i$ by removing the first such $u_i$ in increasing order in each monomial.
\begin{lemma}\label{cy:degrees}
The degrees of every $F_i$ in the five groups $\{a\},\{t,k\},\{c,d\},\{e,s\},\{f,z,w\}$ are bounded respectively by $6,3,6,2,3$.
\end{lemma}
\begin{proof}
Use $Q=d-c^2$, $H=d-fc+g$, $K=bh-lg$ and $l+h=f-a$. Combine the $U$ terms of $r_3-r_2$ before taking degrees. The following entrywise bounds then follow by addition and taking maxima.
\[
\begin{array}{c|rrrrr@{\qquad}c|rrrrr}
 &2&3&4&5&6&&2&3&4&5&6\\\hline
 E&1&0&0&1&0&P&2&0&1&0&0\\
 J&2&0&0&1&1&H&0&1&1&0&1\\
 K&1&1&2&0&1&Q&0&0&2&0&0\\
 R_1&2&1&3&0&1&R_2&2&1&3&2&1\\
 r_3-r_2&2&1&2&1&2&HQS_0-EKt&2&2&3&1&1
\end{array}
\]
Substitution in $\mathcal R$ proves the assertion. Removing $u_i$ changes none of these degrees.
\end{proof}

Let $\Delta=\prod_{j=2}^6\Delta_j^{\alpha_j}$. Under \eqref{cy:condition}, Cramer's rule and Lemma~\ref{cy:degrees} make each $\Delta F_i$ a polynomial in $M_w$. Indeed each denominator from group $j$ uses a single $\Delta_j$, and the numerator is another alternating determinant on the first $j$ points. Unused factors are alternants as well. Evaluating on distinct points and using density gives
\[
                    \sum_{i=1}^5 u_i \Delta F_i=0 .
\]
Thus $(0,\Delta F_1,\ldots,\Delta F_5)$ is a cycle in the Koszul complex on $y_1,u_1,\ldots,u_5$. This is an invertible change of the variables for $\Tor^S(-,\C)$.

\begin{proposition}\label{cy:dual}
The cycle is nonzero in first homology with coefficients in $I_w$, even after localization at the total collision at the origin.
\end{proposition}
\begin{proof}
If it were a boundary, divide each coefficient of a bounding chain by $\Delta$ on the flag chart. This is regular by \eqref{cy:regular}, also for the localized coefficients near the inverse image of the origin. The Koszul differential would force all $F_i$ to vanish on the scheme $y_1=\cdots=y_6=0$ there.

Over $\C[\eps]/(\eps^2)$ use the first basis vector as cyclic vector and take the multiplication matrices
\[
\left(\begin{array}{rrrrrr}
0&0&0&0&0&0\\
0&0&0&0&0&0\\
1&0&-2\eps&0&0&0\\
0&1&2&-2\eps&0&0\\
0&1&1&-3\eps&-3\eps&0\\
0&0&0&2&1&-3\eps
\end{array}\right),\qquad
\left(\begin{array}{rrrrrr}
0&0&0&0&0&0\\
1&0&0&0&0&0\\
0&\eps&0&0&0&0\\
0&1&1&0&0&0\\
0&0&1&-2\eps&0&0\\
0&0&0&1&1&0
\end{array}\right).
\]
The only possibly nonzero commutator entries before reduction are $-2\eps^2,2\eps^2$ at $32,64$. The columns \eqref{cy:words} applied to the cyclic vector form an upper unitriangular matrix. The $y_i$ are zero and the last coefficients are
\[
 (a,t,k,c,d,e,s,f,z,w)=(0,\eps,0,1,2,1,-\eps,2,3,0).
\]
To evaluate the $F_i$ at $u=0$ it suffices to take the linear part of $\mathcal R$ in the formal $u$ variables. Substitution gives
\[
              -6\eps (u_1+2u_2+2u_3+2u_4+u_5).
\]
In particular $F_1=-6\eps\ne0$, a contradiction. The nilpotent coordinate is essential to this test.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cy:algebra}]
Horizontal translation preserves all the last coefficients in use. Indeed on substituting $X+b$, the changes in the monomials of \eqref{cy:words} involve only preceding monomials. In each last coefficient the change of its numerator likewise involves only earlier monomials. The class therefore survives at every horizontal location and in particular after Laurent localization. The projective dimension bound for $I_w$ follows from Theorem~\ref{fl:flags}. Localization in the $x_i$ preserves the upper bound since it is a filtered limit of copies as an $S$-module and hence preserves the flat dimension bound. For the projective dimension assertion for $I_w^\times$ we give the additional argument below.

Make the linear change $x_i=x_1+X_i$ for $i>1$. Before localization $I_w$ is the extension of an ideal in the $X_i,y_i$, with $x_1$ a free polynomial variable. Over $A=\C[X_2,\ldots,X_n]$ the Laurent extension of the horizontal ring is
\[
    A[x_1,1/g],\qquad g=x_1\prod_{i>1}(x_1+X_i).
\]
It is free over $A$, with basis the nonnegative powers of $x_1$ and $x_1^a/g^j$ for $0\le a<n$, $j\ge1$, by repeated division by the monic $g$. Hence both modules are direct sums over $S$ of copies of the same ideal in difference coordinates.

For disjoint groups put their horizontal locations at distinct nonzero constants and use separate locations for all remaining points. Locally at this configuration each cross-group ideal is a unit. The remaining intersection is the external tensor product of the individual ideals, by independence of variables. The Koszul complexes tensor over $\C$. The product of the $r$ nonzero classes survives at the indicated configuration by the K\"unneth formula. More explicitly, the Tor groups are finite over the horizontal polynomial rings and their localized nonzero summands have nonzero residue spaces by Nakayama. The tensor product of those spaces is nonzero. This proves the claim and permits arbitrary nonnegative orders between the groups.
\end{proof}

\begin{corollary}\label{cy:bigrade}
For the displayed six-entry example the Hilbert series of the specialization satisfies the coefficientwise bound
\[
 \operatorname{Hilb}(I_w/(y_1,\ldots,y_6)I_w)
    -(1-t)^6\operatorname{Hilb}(I_w)
                \ \ge\ \frac{q^{27}t^{50}}{1-q},
\]
where $q,t$ count horizontal and vertical degree. For larger full-twist powers as in \eqref{cy:condition} multiply the right hand side by the bidegree monomial of the extra factors of $\Delta$.
\end{corollary}
\begin{proof}
The five frames $\Delta_j$ have bidegrees $(0,1),(1,1),(1,3),(2,4),(2,7)$ by \eqref{cy:words}. Hence $\Delta$ has bidegree $(19,56)$. Assign each last coefficient the weight of its monomial divided by the weight of the corresponding basis monomial. The relation $\mathcal R$ has bidegree $(8,-6)$, giving $(27,50)$ for the cycle with the Koszul shift. No nonzero polynomial in $x_1$ kills its class, since we may localize at a horizontal location where that polynomial is nonzero. Finally the left side equals the Hilbert series of first Tor by the Koszul Euler characteristic and the projective dimension bound.
\end{proof}

The file \texttt{cycle.py} also verifies the degree table's conclusion by integral expansion of all $4\,425$ terms of $\mathcal R$, checks \eqref{cy:three} at fifteen rational configurations and evaluates the cycle on the displayed matrices.
\section{Two valuations}
Fix $d\ge4$ and set
\[
 n=d^2,\qquad m=\binom d2+\lfloor d/2\rfloor,\qquad
 e=\lfloor d^2/4\rfloor-d+1.
\]
Let $a,b$ be any positive integers. Take distinct nonzero complex numbers $c_i$ and set
\[
 \gamma_k=\diag(c_i z^{w_i})_{i=1}^n,\qquad
 w_i=\begin{cases} k(a+b)&i\le m,\\ka&i>m.\end{cases}
\]
With $G=\GL_n$, $K=G(\C[[z]])$, put
\[
 X_{\gamma_k}=\{gK\in G(\C((z)))/K:
      g^{-1}\gamma_k g\in\mathfrak{gl}_n(\C[[z]])\}.
\]
This element is compact regular semisimple. The valuation of a difference is the minimum of the two valuations. Let $\FT_j$ denote the positive full twist on the first $j$ strands. Use the homological grading for braid complexes as in \cite[\S6]{T}. All statements below use the same two groups of indices.

\begin{thm}\label{bi:top}
For every sufficiently large $k$ the following hold.
\begin{enumerate}
\item The affine Springer fibre $X_{\gamma_k}$ fails equivariant formality for the diagonal torus. Its ordinary homology contains a nonzero group in odd degree and is not pure in the sense of \cite[\S2.2]{GKM}.
\item In Hochschild degree zero the triply graded homology of the closure of $\FT_n^{ka}\FT_m^{kb}$ has a nonzero term of odd homological degree.
\end{enumerate}
\end{thm}
The first assertion disproves \cite[Conjecture 5.3]{GKM} and \cite[Conjecture 3.8]{T}. It concerns split elements with two root valuations. The second gives counterexamples to the parity prediction recorded in \cite[Remark 5.6]{GH}. The exponents of the commuting Jucys--Murphy braids are $k(a+b)$ up to $m$ and $ka$ thereafter.

Write $R=\C[x_1,\ldots,x_n,y_1,\ldots,y_n]$, $S=\C[y_1,\ldots,y_n]$,
$P_{ij}=(x_i-x_j,y_i-y_j)$, and
\[
 I_k=\bigcap_{i<j}P_{ij}^{\min(w_i,w_j)},\qquad
 I_k^\times=I_k\,R[(x_1\cdots x_n)^{-1}].
\]
The torus parameters are the $y_i$. The $x_i$ become translations on the affine Springer side.

\begin{thm}\label{bi:tor}
For all sufficiently large $k$ there is some $i\ge e$ for which
\[
       \Tor_i^S(I_k,\C)\ne0,\qquad
       \Tor_i^S(I_k^\times,\C)\ne0 .
\]
In particular both modules fail flatness over $S$.
\end{thm}
This disproves Turner's freeness conjecture \cite[Conjecture 1.13(1)]{T}. The proof uses neither a conjectural product description of $I_k$ nor an identification of a virtual character with a Hilbert series. It uses the ordinary geometry of a graph closure. The two applications of Theorem~\ref{bi:tor} are independent. Theorem~\ref{bi:more} extends both to arbitrary additional positions and fixed offsets within the groups.
\begin{center}
\begin{tabular}{rrrrr}\toprule
$d$&$n$&$m$&Dimension in the punctual fibre, at least&$e$\\\midrule
4&16&8&16&1\\
5&25&12&26&2\\
6&36&18&39&4\\
8&64&32&72&9\\\bottomrule
\end{tabular}
\end{center}

\section{Which divisors impose vanishing?}\label{bi:div}
For now take any $2\le m<n$. Let $H_j=\Hilb^j(\A^2)$, $B_j$ its tautological bundle and $L_j=\det B_j$. Over the distinct locus of $\Spec R$ record both the first $m$ points and all $n$ points as subschemes. Let $W$ be the reduced graph closure in
\[
                  \Spec R\times H_m\times H_n .
\]
Let $V$ be its normalization, with projection $\pi:V\to\Spec R$. Both schemes are integral of dimension $2n$ and normalization is finite. The map $\pi$ is projective by Hilbert--Chow, since the two cycles are prescribed. The bundles $L_j$ are relatively ample for Hilbert--Chow \cite{Hai}. Thus
\[
                \LL=L_n^a L_m^b
\]
on $V$ is relatively ample. An ordered tuple trivializes each determinant over the distinct locus by evaluating a basis on the points. Use these frames to read sections as rational functions.

\begin{proposition}\label{bi:sections}
For all $k\ge0$ one has $\Gamma(V,\LL^k)=I_k$ in these frames.
\end{proposition}
\begin{proof}
We bound the inverse images of the coincidence strata. For one cluster let $h$ be the total number of points and $l$ the number among the first $m$. For fixed location the data lie among punctual pairs of lengths $l,h$ with the shorter subscheme contained in the longer. Containment is closed. Let $f(h,l)$ be an upper bound for their dimension. The contribution to the codimension upstairs is at least
\[
                    2(h-1)-f(h,l).
\]
The bounds add for disjoint clusters since the punctual factors separate. They hold after normalization as well.

For $l=0$ or $l=h$ one may take $f=h-1$ by Brian\c{c}on's theorem \cite{B}. For $1\le l\le h-2$ take $f=(h-1)+(l-1)$, giving codimension at least $h-l\ge2$. For $l=h-1$ the shorter quotient amounts to a line in the socle of the longer algebra. At a curvilinear algebra the line is unique. For $h\ge3$ the noncurvilinear algebras have dimension at most $h-2$, by irreducibility and the open curvilinear locus, and the socle has dimension at most $h-1$. Hence $f\le\max(h-1,2h-4)$, again giving codimension at least two. For $h=2$ the shorter point is unique.

It follows that above the collision locus only one double point with all other points distinct can support a divisor. Locally there the ordered graph is the blowup of the two differences in the coincident pair. Indeed the additional datum is their direction, and in the chart with slope $v$ the two-point family has equations
\[
       (X-x_i)(X-x_j)=0,\qquad Y-y_i=v(X-x_i),
       \qquad y_j-y_i=v(x_j-x_i).
\]
The other chart interchanges the coordinates. If both points are in the first group the two Hilbert factors record the same direction. These charts are normal. The basis $1,X$ evaluates to determinant $x_j-x_i$, giving order one for $L_n$ and order one for $L_m$ precisely when both indices are in that group. The remaining simple factors contribute units.

Any section gives a polynomial, since the omitted locus downstairs has codimension two. The divisor just computed requires order $ka$ on the pair, raised to $k(a+b)$ on pairs in the first group. In the polynomial ring this is membership in the indicated power of $P_{ij}$, as one sees by expanding in the two differences. Conversely those conditions suffice by extension of line bundle sections across codimension two on the normal variety $V$.
\end{proof}

\section{A fibre too large for regularity}\label{bi:excess}
The same graph has a much larger fibre at a simultaneous collision. The proof only requires complete intersections on the larger side and a Grassmannian on the smaller side.

\begin{lemma}\label{bi:family}
For the values of $n,m$ in Theorem~\ref{bi:tor}, the fibre of $\pi$ with every point at a fixed common location has dimension at least $n-d+\lfloor d^2/4\rfloor$.
\end{lemma}
\begin{proof}
Translate to zero. Write $\mathfrak m=(X,Y)$ in the plane, and let $V_j$ be the binary forms of degree $j$. Take $I=(f,g)$ with order-$d$ parts a coprime pair of binary forms and arbitrary higher terms. The initial ideal for the order filtration is generated by the two order-$d$ forms. Indeed any leading cancellation is a multiple of the Koszul relation of the two forms and can be removed with the relation of $f,g$. Equivalently the initial forms are a regular sequence. The Hilbert function of the quotient is
\[
                  1,2,\ldots,d,\ d-1,\ldots,1 .
\]
These ideals give a family of dimension
\[
        2(d-1)+2\sum_{i=1}^{d-2}i=d^2-d.
\]
To count them, choose the pencil in the open coprime locus of $\operatorname{Gr}(2,d+1)$ and a basis on a chart. In each higher degree choose the two coefficients in fixed complements to the initial ideal, working on a smaller chart if needed. The resulting choices give distinct ideals, since the first nonzero difference of corresponding generators could not lie in the initial ideal. All terms of degree at least $2d-1$ may be discarded.

Every such $I$ is contained in $\mathfrak m^d$. Independently take
\[
     J=\mathfrak m^d+U,\qquad
          U\subset V_{d-1},\quad \codim U=\lfloor d/2\rfloor .
\]
The quotient has length $m$, and these $J$ form a Grassmannian of dimension $\lfloor d^2/4\rfloor$. Thus $I\subset J$ for every pair of choices.

To pass to the graph, the projection of $W$ to the nested scheme of lengths $m,n$ is finite and onto the closure of the distinct locus. Indeed the ordered coordinates are finite over the two cycles and each distinct pair has such an ordering. The two-step nested Hilbert scheme is irreducible by Gangopadhyay, Rasul and Sebastian \cite[Theorem 3.8]{GRS}, applied on the open plane in the projective plane. We give a direct verification for the pairs here as well. Smooth $J$ in $H_m$ along an integral curve through it, using density of distinct points. Lift $f,g$ to sections of the varying ideal near the special parameter. Such lifts exist by flatness of the universal quotient on the affine plane. After adding multiples of a base parameter times sections of the varying ideal, the generic pair cuts transversely at the $m$ distinct points and is reduced elsewhere in the plane. Indeed on the generic fibre one may use generators of that ideal and their products by $1,X,Y$ to prescribe first jets off the points, and the generators span the cotangent space at each point. Incidence with a nontransverse zero off the points costs three conditions at each location of dimension two. Clear denominators of these sections on the base before perturbing. The good choices form a nonempty open over the fraction field and the constant field is infinite. Over the completed local parameter ring the part at the original point is finite flat of length $n$ by the regular sequence criterion and finiteness of the special quotient. Explicitly the completed quotient is finite by topological Nakayama, and the parameter is regular since the two special equations are a system of parameters. It contains the entire shorter family as a subscheme. Its generic points therefore give the desired nested smoothing, with an ordering after a finite extension. Since the graph and its normalization are proper over the ordered base, the dimension of the displayed family survives upstairs.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.62cm,y=.64cm,>=Stealth,font=\small]
\foreach \i/\h in {0/1,1/2,2/3,3/4,4/3,5/2,6/1}{
 \foreach \j in {1,...,\h}{\draw[sea,fill=sea!13] (\i,\j) rectangle ++(.95,.95);}
 \node at (\i+.47,.53) {$\i$};}
\foreach \i/\h in {0/1,1/2,2/3,3/2}{
 \foreach \j in {1,...,\h}{\draw[rust,fill=rust!14] (\i+12,\j) rectangle ++(.95,.95);}
 \node at (\i+12.47,.53) {$\i$};}
\draw[->,thick] (7.6,2.5)--node[above] {quotient} (11.4,2.5);
\node[sea] at (3.5,5.65) {Length $16$};
\node[rust] at (14,5.65) {Length $8$};
\node at (3.5,-.32) {$6+4+2=12$ parameters};
\node at (14,-.32) {$\dim\operatorname{Gr}(2,4)=4$};
\end{tikzpicture}
\caption{The columns give Hilbert functions for $d=4$. Every relation of the longer quotient starts in degree at least four. The shorter quotient kills every term of degree four, so the four parameters on the right are independent of the twelve on the left.}\label{bi:fig}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{bi:tor}]
Let the common location vary on the line $y=0$ with $x\ne0$. By Lemma~\ref{bi:family} the zero set of the $n$ functions $y_i$ on $V$ has dimension at least $n+e$ even over the open set of invertible translations. Its codimension there is at most $n-e$. At the generic point of a component achieving this bound or better the grade of the ideal is at most $n-e$. The Koszul complex $K(y;\OO_V)$ therefore has nonzero homology in some degree $i\ge e$, by the Koszul characterization of grade. This argument requires no Cohen--Macaulay assumption.

Twist by $\LL^k$. Relative Serre vanishing on the projective morphism to the affine base makes all terms and all homology sheaves acyclic for large $k$, and the twisted homology sheaves are then generated by global sections. Consequently
\[
 H_i(K(y;I_k))=\Gamma\big(V,\HH_i(K(y;\OO_V))\otimes\LL^k\big)
\]
by Proposition~\ref{bi:sections} and the two hypercohomology spectral sequences. The right side remains nonzero after inverting the translations. The Koszul complex of the variables resolves $\C$ over $S$, proving the theorem.
\end{proof}

\subsection{Independent exponents and more strands}
The same obstruction allows fixed perturbations of every pair order. The two large exponents can vary independently.

\begin{thm}\label{bi:more}
Let $d,m,n,e$ be as in Theorem~\ref{bi:tor}. In any number $N\ge n$ of positions, choose $n$ of them and within these choose a group of size $m$. Give the pairs in the chosen $n$ orders
\[
             A+B\,\one_{\text{both in the group}}+v_{ij}
\]
for fixed integers $v_{ij}$. Give all remaining pairs arbitrary nonnegative orders. For all $A,B$ sufficiently large the intersection of the corresponding pair powers has nonzero Tor over the $N$ torus variables in some degree at least $e$, even after all translations are inverted. For several disjoint choices the lower bounds $e$ add.
\end{thm}

\begin{proof}
First take $N=n$. On the normal graph let $D_{ij}$ be the prime divisor of the indicated simple collision and take the coherent rank-one sheaf
\[
              \mathcal M=\OO_V\big(-\textstyle\sum v_{ij} D_{ij}\big)
\]
of rational functions subject to the displayed orders. Twisting by $L_n^A L_m^B$ gives precisely the required intersection on sections by the same divisor calculation. The support of $\mathcal M$ is all of $V$. At the generic point used in the preceding proof, its depth is at most the local dimension, so the Koszul homology in some degree at least $e$ remains nonzero.

For any fixed coherent sheaf here, global generation and higher vanishing hold for $A,B$ independently large. Indeed, after taking fixed powers of the two determinants there is a finite map to a product of two projective spaces over $\Spec R$, obtained by the two relative embeddings and normalization. Push forward by that finite map, treating the finitely many residue classes of exponents separately. Resolve on the product as far as its cohomological dimension plus one by finite sums of negative diagonal twists, using ampleness of $\OO(1,1)$ for each surjection. Large twists in each coordinate make all those terms acyclic and generated, by the projective space formula. The assertion follows by dimension shifting and the surjection from the first term, using also the surjection from the pullback of the finite pushforward. Apply this to the Koszul terms and homology sheaves for $\mathcal M$.

For more positions invert every $x_i-x_j$ between different chosen sets, counting each remaining position as its own set. The localized ideal is the localization of the external product of the ideals on the sets, since intersections in disjoint variables equal products. The Koszul homology before this last localization is the graded tensor product by K\"unneth. The nonzero classes survive on this open set. Indeed for each block the support of its homology contains a point with all $x_i$ equal to any prescribed nonzero common value, by the common collision in the proof and simultaneous translation. Choose distinct values for the blocks. This also proves additivity of the lower bounds.
\end{proof}

Consequently both parts of Theorem~\ref{bi:top} hold in every rank $N\ge16$ for the following family. Choose sixteen positions with eight valuations $A+u_i$ and eight valuations $A+B+u_i$, for arbitrary fixed integers $u_i$. Take $A,B$ sufficiently large and the remaining valuations arbitrary positive integers. Indeed the minimum in each chosen pair gives the fixed correction of Theorem~\ref{bi:more}. For the braid sort the valuations in decreasing order and use them as the respective Jucys--Murphy exponents. The proof below applies verbatim to the sorted list. In particular one can take all valuations distinct.

\begin{proof}[Proof of Theorem~\ref{bi:top}]
If the equivariant module were free, the height-one calculation in \S\ref{sec:pass} would identify it after rescaling with $I_k^\times$, contradicting Theorem~\ref{bi:tor}. Theorem~\ref{th:D} excludes both purity and vanishing of odd homology. For the braid use the proof of Corollary~\ref{c:braid} on the entire list. Its pairwise linking numbers are $\min(w_i,w_j)$. Evenness in Hochschild degree zero would force the $y$-ified module there to be free and isomorphic to $I_k$. This contradicts the same Tor calculation before inversion.
\end{proof}
\medskip
\noindent\textbf{Question.} Is $\rho_\gamma$ an isomorphism for all weakly decreasing nonnegative six-entry lists? A positive answer settles the first impure size for this family. Append a zero entry to a five-entry list to split off a discrete factor. The possible kernel and cokernel are supported where at least five torus parameters coincide.

\end{document}